\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[margin=30mm]{geometry}
\usepackage{xcolor,listings,enumitem,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage{xstring}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{F}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P^1}
\newcommand{\NN}{\mathbb N}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\capc}{\operatorname{cap}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Int}{\operatorname{int}}
\newcommand{\pa}{p_a}
\newcommand{\sph}{\mathrm{sph}}

\title{Proofs of the Mason--Elliott, Smith, Stahl--Nuttall, and Gonchar--Chudnovskies conjectures}
\author{}
\date{4 December 2026}
\hypersetup{pdftitle={Proofs of the Mason--Elliott, Smith, Stahl--Nuttall, and Gonchar--Chudnovskies conjectures},pdfauthor={}}
\makeatletter
\newcommand{\BeginProofPart}[2]{%
  \clearpage
  \part{#1}%
  \begingroup
  \renewcommand{\thesection}{\arabic{section}}%
  \let\Hy@chapapp\Hy@chapterstring
  \setcounter{section}{0}%
  \setcounter{equation}{0}%
  \setcounter{theorem}{0}%
  \section*{Contents}%
  \@starttoc{#2}%
  \let\OriginalAddContentsLine\addcontentsline
  \renewcommand{\addcontentsline}[3]{%
    \IfStrEq{##1}{toc}{\OriginalAddContentsLine{#2}{##2}{##3}}%
      {\OriginalAddContentsLine{##1}{##2}{##3}}%
  }%
  \renewcommand{\theHsection}{\theHpart.\arabic{section}}%
  \AddToHook{cmd/appendix/after}[merged-appendix]{%
    \renewcommand{\theHsection}{\theHpart.\Alph{section}}%
  }%
  \let\OriginalBibliography\thebibliography
  \renewcommand{\thebibliography}[1]{%
    \OriginalBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}%
  }%
}
\newcommand{\EndProofPart}{%
  \clearpage
  \RemoveFromHook{cmd/appendix/after}[merged-appendix]%
  \endgroup
}

\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove the Mason--Elliott conjecture (1995), Smith's conjecture (2006),
and the Stahl--Nuttall conjecture (Nuttall, 1984; Stahl, 1998).
We also prove the additive-constant form of the Gonchar--Chudnovskies
conjecture for complex algebraic germs, as formulated by Aptekarev
and Yattselev (2022).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\tableofcontents

\BeginProofPart{The Mason--Elliott and Smith conjectures}{mec}
\setlist[enumerate]{leftmargin=*}
\section{Introduction}

Let \(m\ge1\) be an integer, let \(Z=\{z_1,\ldots,z_m\}\) consist of distinct points of \([-1,1]\),
and let \(w\) be a continuous nonnegative function with \(w(z_j)>0\).
Weighted polynomial interpolation is the projection
\begin{equation}\label{eq:operator}
 (I_{w,Z}f)(x)=w(x)\sum_{j=1}^m
 \ell_j(x)\frac{f(z_j)}{w(z_j)},\qquad
 \ell_j(x)=\prod_{i\ne j}\frac{x-z_i}{z_j-z_i},
\end{equation}
from \(C[-1,1]\) onto
\(\{wp:\deg p\le m-1\}\).
Indeed, \(p-\sum_jp(z_j)\ell_j\) has degree at most \(m-1\) and
vanishes at all \(m\) nodes, so it is identically zero.
Throughout, operator norms are induced by the uniform norm
\(\|f\|_\infty=\max_{[-1,1]}|f|\).
Its Lebesgue function and norm are
\begin{equation}\label{eq:operatornorm}
 \lambda_{w,Z}(x)=w(x)\sum_{j=1}^m\frac{|\ell_j(x)|}{w(z_j)},
 \qquad
 \|I_{w,Z}\|=\max_{[-1,1]}\lambda_{w,Z}.
\end{equation}
The upper bound follows from the triangle inequality. For the reverse
bound at a fixed \(x\), prescribe \(f(z_j)\) to be the sign of
\(\ell_j(x)\), with \(\operatorname{sign}(0)=0\). Join these values
linearly between successive nodes and extend constantly to the
endpoints. The resulting continuous function has norm at most one
and attains \(\lambda_{w,Z}(x)\).
The norm controls the interpolation error: since \(I_{w,Z}v=v\) on its
range,
\[
 \|f-I_{w,Z}f\|_\infty
 \le (1+\|I_{w,Z}\|)\|f-v\|_\infty
 \qquad(v\in\{wp:\deg p\le m-1\}).
\]
Taking the infimum over \(v\) compares interpolation with best uniform
approximation in the same weighted space.

Classical Chebyshev interpolation achieves logarithmic growth of the
Lebesgue constant. For the zeros of the first-kind polynomial,
Ehlich and Zeller located the largest value at the endpoints; the
subsequent theory also describes the successive local maxima and the
optimal choice of nodes. Smith's survey \cite[\S2]{Smith2006survey}
reviews these results and their relation to uniform approximation.
Mason and Elliott \cite{ME1995} studied the corresponding weighted
expansions and interpolation schemes for the other three Chebyshev
systems. Their weights are \(\sqrt{1-x^2}\), \(\sqrt{1+x}\), and
\(\sqrt{1-x}\), respectively. These spaces incorporate prescribed
vanishing at both endpoints, at the left endpoint, or at the right
endpoint.

Here the second-kind weight is \(w(x)=\sqrt{1-x^2}\).
We use the Chebyshev polynomial conventions
\[
 T_m(\cos t)=\cos(mt),\qquad
 U_m(\cos t)=\frac{\sin((m+1)t)}{\sin t}
 \quad(0<t<\pi).
\]
The identities define polynomials, by the cosine and sine addition
formulas, and determine their continuous endpoint values.

For an integer \(N\ge2\), put \(h=\pi/N\), \(t_j=jh\), and define
\begin{equation}\label{eq:definition}
 \F_N(t)=\frac{|\sin Nt|}{N}
 \sum_{j=1}^{N-1}\frac{\sin t_j}{|\cos t-\cos t_j|}
 \qquad (0\le t\le\pi).
\end{equation}
At \(t=t_j\) the value is defined by continuity, and equals \(1\);
at \(0,\pi\) it equals \(0\).  Thus \(\F_N\) is continuous on the
closed interval.  Pairing \(j\) and \(N-j\) gives
\begin{equation}\label{eq:symmetry}
 \F_N(\pi-t)=\F_N(t).
\end{equation}
There are \(N-1\) interpolation nodes, the zeros of \(U_{N-1}\).
Write \(\mathcal I^{(2)}_{N-1}\) for the operator
\eqref{eq:operator} with these nodes and weight \(\sqrt{1-x^2}\);
the subscript of \(\mathcal I^{(2)}\) counts nodes.
The cardinal functions in Section~\ref{sec:branches} give
\(\lambda_{w,Z}(\cos t)=\F_N(t)\), and hence
\(\|\mathcal I^{(2)}_{N-1}\|=\max\F_N\).
We call
\[
 I_k=(kh,(k+1)h),\qquad 0\le k\le N-1,
\]
the cells.  When \(N\) is odd there is one central cell, containing
\(\pi/2\).  When \(N\) is even the two cells adjacent to \(\pi/2\)
are the central cells.

Mason and Elliott conjectured that the maximum is attained at
\(t=\pi/2\) for an even number of nodes, and asymptotically at the
midpoints of the two intervals adjacent to \(t=\pi/2\) for an odd
number of nodes. The precise formulation is reproduced in
\cite[p.~96]{Smith2005}, \cite[Conjecture~1.1]{Smith2006other}, and
\cite[p.~121]{Smith2006survey}. In the present notation the two
cases are odd and even \(N\), respectively. For even \(N\), the left
midpoint is \(\pi/2-\pi/(2N)\). The assertion for even node counts
includes two nodes and concerns attainment at the center.

The proposed central values gave Mason and Elliott the asymptotic
formula
\[
 \frac2\pi\left(\log N+\gamma+\log\frac4\pi\right)+o(1),
\]
where \(\gamma\) is Euler's constant.
Smith \cite{Smith2005} established this formula for the operator
norm. His proof contains a reflection inequality within each interval,
strict growth of the midpoint values toward the center, and an exact
four-cotangent identity for neighboring intervals. It bounds the norm
by the proposed central value plus \(O(1/\log N)\).
The location of the maximizing point remained a separate question in
that paper and in the 2006 accounts.

Smith \cite{Smith2006other} subsequently proved the asymptotic
equality between the third- and fourth-kind interpolation norms and
the first-kind norm. He also formulated an exact equality between
the fourth-kind norm and a second-kind norm with twice as many nodes
\cite[Conjecture~2.3]{Smith2006other}. His comparison reduces that
identity to central maximality for the second-kind function.

We determine every maximizer of \(\F_N\).
The two-node case has three maximizers; for all larger even node
counts the central maximizer is unique. For odd node counts at
least three, exactly two symmetric maxima occur.
Theorem~\ref{thm:sharp} gives their refined asymptotic position.
The norm identity in Corollary~\ref{cor:smith} follows from Smith's
comparison, whose proof is included in Section~\ref{sec:other}.
The central step in the localization argument is a uniform bound for
the maximizing phase. A positive finite cosine expansion gives that
bound, and the neighboring-interval identity is strictly positive
at every noncentral maximizing phase for \(N\ge28\).

\begin{theorem}\label{thm:main}
The maximizers of \(\F_N\) have the following description.
\begin{enumerate}
\item If \(N=2\), then \(\F_2(t)=\sin t\), with unique maximum at
\(t=\pi/2\).
\item If \(N=3\), the maximum is \(2/\sqrt3\), and its maximizers
are exactly \(\pi/4,\pi/2,3\pi/4\).
\item If \(N\ge5\) is odd, the unique maximizer is \(\pi/2\), and
\begin{equation}\label{eq:evennorm}
 \max_{0\le t\le\pi}\F_N(t)
 =\frac2N\sum_{j=1}^{(N-1)/2}\tan\frac{j\pi}{N}.
\end{equation}
\item If \(N\ge4\) is even, there are exactly two maximizers,
\(t_N\) and \(\pi-t_N\), where
\begin{equation}\label{eq:oddloc}
 \frac\pi2-\frac{\pi}{2N}<t_N<\frac\pi2 .
\end{equation}
For every even \(N\ge28\),
\begin{equation}\label{eq:explicitodd}
 0<t_N-\left(\frac\pi2-\frac{\pi}{2N}\right)
 <\frac{\pi^2}{8N^2}\tan\frac{\pi}{2N}.
\end{equation}
In particular,
\[
 t_N=\frac\pi2-\frac{\pi}{2N}+O(N^{-3}),\qquad
 N\left(\frac\pi2-t_N\right)\longrightarrow\frac\pi2.
\]
\end{enumerate}
\end{theorem}

Sections~\ref{sec:branches}--\ref{sec:large} prove the theorem for
\(N\ge28\). Section~\ref{sec:finite} proves the remaining cases
using exact rational interval arithmetic on 168 cells and gives the
arithmetic rules and the resulting rational bounds.
The complete verifier is included in Appendix~\ref{app:code}.

\section{Cell polynomials and strict logarithmic concavity}
\label{sec:branches}

Define the weighted cardinal functions
\begin{equation}\label{eq:cardinals}
 L_j(t)=\frac{(-1)^{j+1}\sin(jh)\sin Nt}
 {N(\cos t-\cos(jh))},\qquad 1\le j\le N-1.
\end{equation}
The identity \(U_{N-1}(\cos t)=\sin Nt/\sin t\), together with
\[
 U_{N-1}'(\cos(jh))=\frac{(-1)^{j+1}N}{\sin^2(jh)},
\]
shows that \(L_j\) belongs to
\[
 \mathcal V_N=\{\sin t\,P(\cos t):\deg P\le N-2\}
 =\operatorname{span}\{\sin t,\ldots,\sin((N-1)t)\}
\]
and satisfies \(L_j(t_i)=\delta_{ij}\).  The discrete orthogonality identity
\[
 \sum_{i=1}^{N-1}\sin(\ell ih)\sin(qih)
 =\frac N2\,\mathbf1_{\{\ell=q\}},
 \qquad 1\le\ell,q<N,
\]
follows by writing each product as a difference of cosines and using
\[
 \sum_{i=1}^{N-1}\cos(rih)=
 \begin{cases}
 N-1,&r=0,\\
 -1,&r\ne0\text{ is even},\\
 0,&r\text{ is odd},
 \end{cases}
 \qquad |r|<2N.
\]
These finite sums follow by taking real parts of a geometric series. The orthogonality identity shows that the expression
on the right below takes the cardinal values at every \(t_i\).
Uniqueness of polynomial interpolation then gives
\begin{equation}\label{eq:DST}
 L_j(t)=\frac2N\sum_{\ell=1}^{N-1}
 \sin(\ell jh)\sin(\ell t).
\end{equation}
In particular, \(\F_N=\sum_j|L_j|\).

On \(I_k\) the signs of the cardinal functions are constant:
\begin{equation}\label{eq:signs}
 \sigma_{k,j}=
 \begin{cases}
  (-1)^{j+k},&j\le k,\\
  (-1)^{j+k+1},&j>k.
 \end{cases}
\end{equation}
Consequently the restriction of \(\F_N\) to \(I_k\) is the
restriction of a sine polynomial
\begin{equation}\label{eq:branch}
 f_k(t)=\sum_{j=1}^{N-1}\sigma_{k,j}L_j(t)
       =\sin t\,P_k(\cos t),\qquad \deg P_k\le N-2.
\end{equation}
This branch is positive throughout \(I_k\).

\begin{lemma}\label{lem:realroots}
Every polynomial \(P_k\) has only real roots.  On the interval in
the \(x=\cos t\) coordinate corresponding to \(I_k\), the positive
function
\[
 g_k(x)=\sqrt{1-x^2}\,P_k(x)
\]
is strictly logarithmically concave.  In particular, each cell
has at most one interior critical point of \(\F_N\), and such a
point, if it exists, is its unique cell maximum.
\end{lemma}
\begin{proof}
At the interpolation nodes \(x_j=\cos(jh)\),
\[
 P_k(x_j)=\frac{\sigma_{k,j}}{\sin(jh)}.
\]
For an interior cell \(1\le k\le N-2\), these nonzero values
alternate in sign except for the consecutive pair \(j=k,k+1\),
which both have positive sign.  Thus there are at least \(N-3\)
distinct real roots, one in every other gap between successive
nodes.  The degree is at most \(N-2\), leaving room for at most
one additional root, counted with multiplicity.  Nonreal roots
of a real polynomial occur in conjugate pairs; hence there are
none.  If the degree drops, the already located roots account
for it.  For \(k=0\) or \(k=N-1\), all consecutive node values
alternate, yielding \(N-2\) distinct real roots, again all the
roots.  The constant-polynomial case \(N=2\) is included.

There is no root of \(P_k\) in its defining cell, because
\(g_k>0\) there.  Writing all real roots with their multiplicities
as \(r_\nu\), differentiation gives
\begin{equation}\label{eq:logconcavity}
 \frac{\dd^2}{\dd x^2}\log g_k(x)
 =-\frac{1+x^2}{(1-x^2)^2}
  -\sum_\nu\frac1{(x-r_\nu)^2}<0.
\end{equation}
The logarithmic derivative is therefore strictly decreasing.
It can vanish at most once, and a zero separates increasing
from decreasing values of \(g_k\).  Since \(t\mapsto\cos t\)
is a strictly monotone change of coordinate, the assertions
about the cell maximum follow.
\end{proof}

\begin{corollary}\label{cor:interior}
On every interior cell \(I_k\), \(1\le k\le N-2\), one has
\(\F_N(t)>1\), and there is exactly one cell maximum.
For odd \(N\ge3\), the maximum within the central cell is
uniquely attained at \(\pi/2\).
\end{corollary}
\begin{proof}
The two endpoints of an interior cell are interpolation nodes,
where the value is \(1\).  Strict logarithmic concavity between
these endpoints gives \(\log g_k(x)>0\) in the interior.
Continuity and the endpoint values give an interior maximum,
which is unique by Lemma \ref{lem:realroots}.  For odd \(N\),
the central cell is preserved by \(t\mapsto\pi-t\).
Symmetry and uniqueness locate its maximum at \(\pi/2\).
\end{proof}

\section{Exact trigonometric formulas}
\label{sec:formulas}

For \(0<s<1\), set
\begin{equation}\label{eq:C}
 C_N(s)=\frac12\sum_{r=0}^{N-1}
 \left\{\cot\frac{(r+s)h}{2}
       +\cot\frac{(r+1-s)h}{2}\right\}.
\end{equation}
Thus \(C_N(s)=C_N(1-s)\).  For a point \(t=(k+s)h\le\pi/2\),
put
\begin{equation}\label{eq:R}
 R_k(t)=\csc t+
        2\sum_{j=1}^{k}\frac{\cos(jh)}{\sin t+\sin(jh)}.
\end{equation}
An empty sum always means zero.

\begin{lemma}\label{lem:decomposition}
For \(t=(k+s)h\in I_k\) with \(0<t\le\pi/2\),
\begin{equation}\label{eq:decomposition}
 \F_N(t)=\frac{\sin\pi s}{N}\{C_N(s)-R_k(t)\}.
\end{equation}
Moreover \(R_k'(t)<0\) when \(t<\pi/2\).  If a whole cell lies
in \([0,\pi/2]\), then, for \(0<s<1/2\),
\begin{equation}\label{eq:reflection}
 \F_N((k+1-s)h)>\F_N((k+s)h).
\end{equation}
\end{lemma}
\begin{proof}
Let \(S(t)\) denote the sum in \eqref{eq:definition}.  The
elementary identity
\[
 \frac{\sin(jh)}{\cos t-\cos(jh)}
 =\frac12\left\{\cot\frac{jh-t}{2}
                   +\cot\frac{jh+t}{2}\right\}
\]
expresses its absolute value as \(\tfrac12|v_j-u_j|\), where
\[
 u_j=\cot\frac{t-jh}{2},\qquad v_j=\cot\frac{t+jh}{2}.
\]
The quantity \(C_N(s)\)
is one half of the sum of the absolute cotangent kernels at
all \(2N\) equally spaced points:
\[
 C_N(s)=\frac12\sum_{r=0}^{2N-1}
       \left|\cot\frac{t-rh}{2}\right|.
\]
This follows by shifting \(r\) through the full period and
splitting the terms according to their signs.

The excluded endpoints \(0,\pi\) contribute
\[
 \frac12\left(\cot\frac t2+\tan\frac t2\right)=\csc t.
\]
For \(t<jh<\pi-t\), one has \(u_j<0<v_j\), so
\(|u_j|+|v_j|=|v_j-u_j|\).
For \(j\le k\), one has \(u_j>v_j>0\); hence
\((|u_j|+|v_j|-|v_j-u_j|)/2=v_j\).  For \(1\le j\le k\),
the cancellation for \(j\) contributes \(\cot((t+jh)/2)\);
the cancellation for \(N-j\) contributes \(\tan((t-jh)/2)\).
Together they equal
\[
 \cot\frac{t+jh}{2}+\tan\frac{t-jh}{2}
 =\frac{2\cos(jh)}{\sin t+\sin(jh)}.
\]
Thus \(S(t)=C_N(s)-R_k(t)\), proving
\eqref{eq:decomposition}.

Direct differentiation gives
\begin{equation}\label{eq:Rderivative}
 R_k'(t)=-\cos t\left\{\csc^2t+
 2\sum_{j=1}^{k}
 \frac{\cos(jh)}{(\sin t+\sin(jh))^2}\right\}.
\end{equation}
All summands in braces are positive in the specified
range.  Formula \eqref{eq:reflection} now follows from
\(C_N(s)=C_N(1-s)\), \(\sin\pi s=\sin\pi(1-s)\),
and the strict decrease of \(R_k\).
\end{proof}

\subsection{The adjacent-cell identity}
For \(0\le k\le N-1\) and \(0<s<1\), let \(S_k(s)\) be the
sum in \eqref{eq:definition} evaluated at \(t=(k+s)h\), and put
\(a=h/2\). Splitting the
summands at \(j=k\) and using the same cotangent identity gives
\begin{align}
2S_k(s)={}&
\sum_{r=0}^{k-1}\cot((r+s)a)
+\sum_{r=1}^{N-1-k}\cot((r-s)a)\notag\\
&-\sum_{r=k+1}^{2k}\cot((r+s)a)
+\sum_{r=2k+1}^{N-1+k}\cot((r+s)a).
\label{eq:rawcot}
\end{align}
To subtract successive formulas, put
\(A_r=\cot((r+s)a)\) and \(B_r=\cot((r-s)a)\).
All terms cancel except
\[
 2(S_{k+1}-S_k)
 =A_k+A_{k+1}+A_{N+k}-B_{N-1-k}
       -2A_{2k+1}-2A_{2k+2}.
\]
Here
\[
 A_{N+k}=-\tan((k+s)a),\qquad
 B_{N-1-k}=\tan((k+1+s)a).
\]
Applying \(\cot u-\tan u=2\cot(2u)\) to the first two
cotangent--tangent pairs and dividing by two yields
\begin{align}
 S_{k+1}(s)-S_k(s)
={}&\cot((k+s)h)+\cot((k+1+s)h)\notag\\
&-\cot\left((k+\tfrac{1+s}{2})h\right)
 -\cot\left((k+1+\tfrac{s}{2})h\right).
\label{eq:adjacent}
\end{align}
This identity holds whenever \(0\le k\le N-2\) and \(0<s<1\).
It was obtained from the original finite sum, so it remains
valid when the second comparison point lies to the right
of \(\pi/2\).

For the centered phase \(s=1/2+\delta\), write
\[
 \Phi_k(\delta)=\F_N((k+\tfrac12+\delta)h),
 \qquad -\tfrac12<\delta<\tfrac12.
\]
If \(t=(k+1/2+\delta)h\), then \eqref{eq:adjacent} becomes
\begin{equation}\label{eq:profilediff}
 \Phi_{k+1}(\delta)-\Phi_k(\delta)
 =\frac{\cos\pi\delta}{N}\,D(t,\delta),
\end{equation}
where
\begin{equation}\label{eq:D}
\begin{split}
 D(t,\delta)={}&\cot t+\cot(t+h)\\
 &-\cot(t+\tfrac h4-\tfrac{\delta h}{2})
  -\cot(t+\tfrac{3h}{4}-\tfrac{\delta h}{2}).
\end{split}
\end{equation}
In particular,
\[
 \Phi_{k+1}(0)>\Phi_k(0)
 \qquad\left(0\le k<\left\lfloor\frac{N-1}{2}\right\rfloor\right).
\]
Indeed, at \(\delta=0\)
the two outer arguments have the same mean as the two inner
arguments and a larger separation, and all relevant arguments
lie in \((0,\pi/2]\).  Strict convexity of cotangent in that
range gives \(D(t,0)>0\).

The reflection comparison and the adjacent-cell identity
are Smith's Lemma~2 and formula~(6), respectively
\cite{Smith2005}; the derivations above fix their domains and
normalizations. In the same range \(0\le k<\lfloor(N-1)/2\rfloor\),
as \(s\uparrow1\), \(S_{k+1}(s)-S_k(s)\) tends to
\(\cot((k+2)h)-\cot((k+\tfrac32)h)<0\).
We shall apply \eqref{eq:profilediff} at the maximizing phase,
whose location is controlled next.

\section{A positive cosine expansion and the peak bound}
\label{sec:peak}

Define
\[
 Q_N(\delta)=\cos(\pi\delta)C_N(\tfrac12+\delta).
\]
The apparent singularities at \(\delta=\pm1/2\) are removable.

\begin{lemma}\label{lem:Q}
One has the finite positive-coefficient expansion
\begin{equation}\label{eq:Q}
 Q_N(\delta)=\mathbf 1_{\{N\ {\rm odd}\}}
 +2\sum_{\substack{1\le q<N\\N+q\ {\rm odd}}}
       \sec\frac{qh}{2}\cos(qh\delta).
\end{equation}
Consequently, for \(0\le\delta\le1/2\),
\begin{equation}\label{eq:Qbound}
 -Q_N'(\delta)\ge\frac4\pi\delta\,S_N,\qquad
 S_N=\sum_{\substack{1\le q<N\\N+q\ {\rm odd}}}
             \sec\frac{qh}{2}(qh)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Put \(y=h\delta\) and \(a_j=(j+1/2)h\),
\(0\le j<N\).  Pairing the two terms in \eqref{eq:C} gives
\[
 C_N(\tfrac12+\delta)
 =\sum_{j=0}^{N-1}\frac{\sin a_j}{\cos y-\cos a_j}.
\]
With \(x=\cos y\), the expression
\[
 T_N(x)\sum_{j=0}^{N-1}\frac{\sin a_j}{x-\cos a_j}
\]
is a polynomial of degree at most \(N-1\), since the
\(\cos a_j\) are the simple roots of \(T_N\).
At \(x=\cos a_j\) it has value
\(\sin a_j\,T_N'(\cos a_j)=N(-1)^j\).
For \(1\le r<2N\), the finite geometric sum gives
\[
 \sum_{j=0}^{N-1}\cos(ra_j)
 =\frac{\sin(r\pi)}{2\sin(r\pi/(2N))}=0.
\]
The product-to-sum identity therefore yields discrete cosine
orthogonality at these nodes. It gives the polynomial's
constant coefficient as \(\sum_j(-1)^j\), equal to \(1\)
for odd \(N\) and \(0\) for even \(N\).  For \(1\le q<N\),
the coefficient of \(\cos(qy)\) is
\[
 2\sum_{j=0}^{N-1}(-1)^j\cos(qa_j).
\]
The finite geometric sum
\[
 \sum_{j=0}^{N-1}(-1)^j e^{iq(j+1/2)h}
 =e^{iqh/2}\frac{1-(-1)^{N+q}}{1+e^{iqh}}
\]
is zero if \(N+q\) is even and equals \(\sec(qh/2)\)
otherwise.  Since \(T_N(\cos y)=\cos(\pi\delta)\),
this proves \eqref{eq:Q}.  Each \(qh\delta\) belongs to
\([0,\pi/2)\), where \(\sin u\ge2u/\pi\); differentiating
the expansion proves \eqref{eq:Qbound}.
\end{proof}

\begin{lemma}\label{lem:Rbounds}
Suppose \(N\ge3\),
\[
 t=(k+\tfrac12+\delta)h<\pi/2,\qquad 0\le\delta<1/2.
\]
Then
\begin{equation}\label{eq:Rbounds}
 0<R_k(t)\le\csc(h/2),\qquad
 -hR_k'(t)\le\frac{2\pi}{3}\cot t.
\end{equation}
\end{lemma}
\begin{proof}
For a fixed \(k\), \eqref{eq:Rderivative} shows that \(R_k\)
decreases.  At the midpoints the values of \(C_N\) are all the
same, whereas the midpoint values of \(\F_N\) increase toward
the center by \eqref{eq:profilediff}.  Thus the midpoint
values of \(R_k\) decrease toward the center.  Since
\(\delta\ge0\), their largest possible value bounds \(R_k(t)\):
\[
 R_k(t)\le R_0(h/2)=\csc(h/2).
\]
Positivity is immediate from \eqref{eq:R}.

Set \(a=\sin t\).  The function
\[
 g(u)=\frac{\cos u}{(a+\sin u)^2}
\]
is nonnegative on \([0,t]\), and
\[
 g'(u)=-\frac{\sin u}{(a+\sin u)^2}
       -\frac{2\cos^2u}{(a+\sin u)^3}<0,
 \qquad
 \int_0^t g(u)\dd u=\frac1a-\frac1{a+\sin t}=\frac1{2a}.
\]  Right-endpoint sums and
\eqref{eq:Rderivative} therefore give
\begin{equation}\label{eq:Rratio}
 \frac{-hR_k'(t)}{\cot t}
 =\frac ha+2ha\sum_{j=1}^kg(jh)\le\frac ha+1.
\end{equation}
For \(k=0\), the sum is absent.  Since \(t\ge h/2\) and
\(h\le\pi/3\), the exact ratio is at most
\[
 \frac{h}{\sin(h/2)}\le\frac{2\pi}{3};
\]
the last inequality follows from the increase of
\(u/\sin u\) on \([0,\pi/6]\).
For \(k\ge1\), \(t\ge3h/2\) and
\(\sin t\ge2t/\pi\) imply \(h/a\le\pi/3\).  The right
side of \eqref{eq:Rratio} is then at most
\(1+\pi/3\le2\pi/3\).  This proves both bounds.
\end{proof}

\begin{proposition}\label{prop:peak}
Let \(N\ge28\).  If a point
\[
 t=(k+\tfrac12+\delta)h<\pi/2,\qquad 0\le\delta<1/2,
\]
is an interior critical point of its cell branch, then
\begin{equation}\label{eq:peakbound}
 \delta<\frac h8\cot t .
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:decomposition},
\[
 N\Phi_k(\delta)=Q_N(\delta)-\cos(\pi\delta)R_k(t).
\]
Differentiate, and apply Lemmas \ref{lem:Q} and
\ref{lem:Rbounds}, together with
\(\sin(\pi\delta)\le\pi\delta\) and
\(0\le\cos(\pi\delta)\le1\).  This gives
\begin{equation}\label{eq:derivativebound}
 N\Phi_k'(\delta)
 \le-A_N\delta+\frac{2\pi}{3}\cot t,\qquad
 A_N=\frac4\pi S_N-\pi^2\csc(h/2).
\end{equation}
Here the derivative is with respect to \(\delta\);
the factor \(h\) from differentiating \(R_k(t)\)
has been included in Lemma \ref{lem:Rbounds}.

Let \(M=\lfloor N/2\rfloor\) and
\(H_{\rm odd}(M)=\sum_{r=1}^M(2r-1)^{-1}\).
The frequencies in \(S_N\) are
\(q_r=N-(2r-1)\), \(1\le r\le M\).
Since \(\csc u\ge1/u\),
\begin{align}
 \frac{4S_N}{\pi N}
 &\ge 8H_{\rm odd}(M)-\frac{16M}{N}
                         +\frac{8M^2}{N^2}\notag\\
 &\ge 8H_{\rm odd}(M)-6 .
\label{eq:Sbound}
\end{align}
The first inequality follows by expanding
\((\pi-(2r-1)h)^2\) and using
\(\sum_{r=1}^M(2r-1)=M^2\).
For the second,
\(-16u+8u^2+6=8(u-\tfrac12)(u-\tfrac32)\ge0\)
on \(0\le u\le1/2\).
Also, for \(N\ge3\),
\[
 \frac{\pi^2}{N}\csc\frac{\pi}{2N}
 \le\frac{2\pi^2}{3}<7.
\]
For example the first inequality follows from the chord bound
for sine on \([0,\pi/6]\).  Hence
\[
 \frac{A_N}{N}>8H_{\rm odd}(M)-13.
\]
The threshold is certified by the exact rational identity
\begin{equation}\label{eq:harmonic}
 H_{\rm odd}(14)-\frac{55}{24}
 =\frac{390452149}{40156716600}>0.
\end{equation}
Thus \(N\ge28\) implies
\[
 A_N>\frac{16N}{3}
     =\frac8h\frac{2\pi}{3}.
\]
At the stated critical point, \(\Phi_k'(\delta)=0\).
Using \eqref{eq:derivativebound} and \(\cot t>0\)
now gives \eqref{eq:peakbound}, including its strictness.
\end{proof}

\section{Comparison at the maximizing phase}
\label{sec:bridge}

\begin{lemma}\label{lem:bridge}
Suppose \(0<h\le1/8\), \(0\le\delta<1/2\),
\[
 t=(k+\tfrac12+\delta)h,\qquad k\ge0,
\]
and
\begin{equation}\label{eq:bridgehyp}
 t\le\frac\pi2-(1-\delta)h,\qquad
 \delta\le\frac h8\cot t.
\end{equation}
Then the four-cotangent expression \(D(t,\delta)\)
in \eqref{eq:D} is strictly positive.
\end{lemma}
\begin{proof}
Put
\[
 z=t+h/2,\quad \alpha=\delta h,\quad
 r=\tan(h/2),\quad x=\cot t,\quad
 a=\frac{h}{1+h^2/8}.
\]
Since \(t\ge h/2\), one has \(x\le1/r\).
The two hypotheses in \eqref{eq:bridgehyp} imply
\[
 x\ge\tan((1-\delta)h)\ge h(1-\delta)
   \ge h(1-hx/8),
\]
and therefore \(x\ge a\).  The elementary bounds
\(\sin u\le u\), \(\cos u\ge1-u^2/2\) give
\begin{equation}\label{eq:rbound}
 \frac ra\le
 \frac{1+h^2/8}{2(1-h^2/8)}
 \le\frac{513}{1022}<1.
\end{equation}
In particular \(r<a\le x\), so \(z<\pi/2\).

For the two outer cotangents in \(D\) the center is \(z\)
and the half-width is \(h/2\).  For the two inner
cotangents the center is \(z-\alpha/2\) and the half-width
is \(h/4\).  Applying
\[
 \cot(v-b)+\cot(v+b)
 =\frac{2\sin(2v)}{\cos(2b)-\cos(2v)}
\]
shows that \(D(t,\delta)\) has the sign of
\begin{equation}\label{eq:E}
 E=[\cos(h/2)-\cos h\cos\alpha]\sin(2z)
    -[1-\cos h\cos(2z)]\sin\alpha .
\end{equation}
The denominators in the paired formula are positive
products of sines of the original arguments; all of those
arguments lie in \((0,\pi)\).

Set \(B=\cos(h/2)-\cos h\).  Since \(\cos h>0\),
\(\cos\alpha\le1\), and
\(\sin\alpha\le\alpha\le h^2x/8\), one obtains
\begin{equation}\label{eq:Ebound}
 E\ge\sin(2z)\left[B-\frac{h^2}{8}P(x)\right],
 \quad
 P(x)=\frac{x[1-\cos h\cos(2z)]}{\sin(2z)}.
\end{equation}
Using \(\tan z=(1+rx)/(x-r)\) and
\(\cos h=(1-r^2)/(1+r^2)\), we obtain
\[
 P(x)=\frac{x}{1+r^2}
 \left(r^2\frac{x-r}{1+rx}+\frac{1+rx}{x-r}\right).
\]
Combining the two fractions and using \(2r/(1+r^2)=\sin h\)
gives
\begin{equation}\label{eq:P}
 P(x)=\sin h\,x+\frac r{x-r}+\frac1{1+rx}.
\end{equation}
Consequently
\[
 P''(x)=\frac{2r}{(x-r)^3}
       +\frac{2r^2}{(1+rx)^3}>0
 \quad(a\le x\le1/r).
\]
Its maximum on this interval is at an endpoint.
At the right endpoint,
\[
 P(1/r)=\frac2{1+r^2}+\frac{r^2}{1-r^2}+\frac12
 \le\frac52,
\]
because its difference from \(5/2\) is
\(r^2(3r^2-1)/(1-r^4)\le0\).
Indeed \(h\le1/8\) gives
\(r\le32/511<1/2\), and hence \(r^2<1/3\).
At the left endpoint, \eqref{eq:rbound} gives
\[
 P(a)\le h^2+\frac{r/a}{1-r/a}+1
       \le\frac1{64}+\frac{513}{509}+1<\frac52.
\]
We have therefore proved \(P(x)\le5/2\).
Finally the Taylor inequalities
\[
 \cos(h/2)\ge1-h^2/8,\qquad
 \cos h\le1-h^2/2+h^4/24
\]
yield
\[
 B\ge h^2(3/8-h^2/24)>h^2/3.
\]
Substitution in \eqref{eq:Ebound} proves
\[
 E>\sin(2z)h^2(1/3-5/16)
   =\frac{h^2\sin(2z)}{48}>0,
\]
as required.
\end{proof}

\section{Global localization for \texorpdfstring{\(N\ge28\)}{N >= 28}}
\label{sec:large}

\begin{proposition}\label{prop:global}
For \(N\ge28\), every global maximizer lies in the central
cell if \(N\) is odd, and in one of the two central cells
if \(N\) is even.
\end{proposition}
\begin{proof}
By Corollary \ref{cor:interior}, the global maximum is
greater than \(1\).  Thus no interpolation node or outer
endpoint can be a global maximizer.  Symmetry allows us
to consider the left half of the interval.

Suppose a global maximizer lies in a left noncentral
cell \(I_k\).  The reflection inequality
\eqref{eq:reflection} implies that its centered phase
satisfies \(0\le\delta<1/2\).  It is an interior
critical point with \(t<\pi/2\), so Proposition
\ref{prop:peak} gives
\(\delta<(h/8)\cot t\).
If \(N\) is odd, noncentral left cells have
\(k\le(N-3)/2\), whence
\[
 t=(k+\tfrac12+\delta)h
 \le\pi/2-(1-\delta)h .
\]
If \(N\) is even, they have \(k\le N/2-2\), and
the stronger bound
\[
 t\le\pi/2-(\tfrac32-\delta)h
\]
holds.  Since \(h\le\pi/28<1/8\), Lemma
\ref{lem:bridge} applies in either case.  By the exact
adjacent-cell identity,
\(\Phi_{k+1}(\delta)>\Phi_k(\delta)\), contradicting
global maximality.

For odd \(N\), the last comparison point is
\(t+h=\pi/2+\delta h\) in the central cell.
It lies in the full domain of \eqref{eq:profilediff};
the derivative estimate is applied at the original point \(t<\pi/2\).
\end{proof}

\begin{corollary}\label{cor:largeconclusion}
All conclusions of Theorem \ref{thm:main} concerning
\(N\ge28\) hold.
\end{corollary}
\begin{proof}
For odd \(N\), Proposition \ref{prop:global} and
Corollary \ref{cor:interior} give a unique maximum at
\(\pi/2\).  Pairing terms in \eqref{eq:definition}
at that point proves \eqref{eq:evennorm}.

For even \(N\), each central cell has a unique
interior maximum by Corollary \ref{cor:interior}.
They have equal values by symmetry, and Proposition
\ref{prop:global} excludes all other cells.
Let \(t_0=\pi/2-h/2\) be the midpoint of the left
central cell, whose index is \(k=N/2-1\).
The even function \(Q_N\) has \(Q_N'(0)=0\), and
\eqref{eq:Rderivative} gives \(R_k'(t_0)<0\).
Thus
\[
 \Phi_k'(0)=-\frac hN R_k'(t_0)>0.
\]
The unique maximum \(t_N=t_0+h\delta_N\) therefore
has \(0<\delta_N<1/2\).
Proposition \ref{prop:peak} applies to this central
left maximum as well, because \(t_N<\pi/2\):
\[
 0<\delta_N<\frac h8\cot t_N
             \le\frac h8\tan(h/2).
\]
Multiplying by \(h\) yields
\eqref{eq:explicitodd}.  Its asymptotic consequences
follow from \(\tan(h/2)=O(h)\).
\end{proof}

\section{The finite cases}\label{sec:finite}

For \(4\le N\le27\), let
\[
 k_c=\left\lfloor\frac{N-1}{2}\right\rfloor,\qquad
 b_N=f_{k_c}((k_c+\tfrac12)h).
\]
Thus \(b_N\) is a value in the central cell when \(N\) is odd
and in the left central cell when \(N\) is even.

\begin{lemma}\label{lem:finite}
For every \(4\le N\le27\) and \(0\le k<k_c\),
\begin{equation}\label{eq:finiteclaim}
 b_N-\max_{t\in[kh,(k+1)h]}\F_N(t)>\frac{d_N}{10^{10}}>0,
\end{equation}
where \(d_N\) is given in Table~\ref{tab:finite}.
\end{lemma}

\begin{proof}
We specify a finite computation using rational intervals.
The analytic reduction is Lemma~\ref{lem:realroots}:
a strict positive-to-negative derivative bracket inside a cell
contains its unique cell maximum.

\paragraph{Functions evaluated.}
Write \(t=(k+s)h\), \(0<s<1\), and set
\[
 d_j=\cos t-\cos(jh),\qquad
 \varepsilon_j=
 \begin{cases}-1,&j\le k,\\1,&j>k.\end{cases}
\]
Then \(\varepsilon_jd_j>0\). The exact formulas used are
\begin{align}
 S(t)&=\sum_{j=1}^{N-1}\frac{\sin(jh)}{\varepsilon_jd_j},
 &S'(t)&=\sin t\sum_{j=1}^{N-1}
            \frac{\varepsilon_j\sin(jh)}{d_j^2},\label{eq:certS}\\
 f_k(t)&=\frac{\sin(\pi s)}{N}S(t),
 &f_k'(t)&=\cos(\pi s)S(t)+\frac{\sin(\pi s)}{N}S'(t).
 \label{eq:certder}
\end{align}
In the derivative, \(ds/dt=N/\pi\), which gives the first term
in \eqref{eq:certder}.

\paragraph{Rational interval arithmetic.}
Fix \(B=2^{160}\). An interval is represented by two integers
\([a,b]\), denoting \([a/B,b/B]\).
A rational \(p/q\), \(q>0\), is enclosed by
\[
 \left[\left\lfloor\frac{Bp}{q}\right\rfloor,
       \left\lceil\frac{Bp}{q}\right\rceil\right].
\]
Addition and negation use \([a+c,b+d]\) and \([-b,-a]\).
For multiplication, let
\(u=\min(ac,ad,bc,bd)\) and \(v=\max(ac,ad,bc,bd)\);
the result is \([\lfloor u/B\rfloor,\lceil v/B\rceil]\).
For an interval of one strict sign, its reciprocal is
\[
 \left[\left\lfloor\frac{B^2}{b}\right\rfloor,
       \left\lceil\frac{B^2}{a}\right\rceil\right].
\]
These formulas enclose the exact set of sums, products and
reciprocals, including negative intervals. Composition therefore
preserves containment. An interval containing zero is rejected
when division is requested.

\paragraph{Trigonometric enclosures.}
For \(d=5,239\), put
\[
 A_d=\sum_{q=0}^{39}\frac{(-1)^q}{(2q+1)d^{2q+1}}.
\]
The alternating series bounds \(\arctan(1/d)\) by the two rationals
\(A_d\) and \(A_d+1/(81d^{81})\).
Machin's identity
\[
 \pi=16\arctan(1/5)-4\arctan(1/239)
\]
then supplies rational endpoints for \(\pi\).
Indeed, if \(a=\arctan(1/5)\) and \(b=\arctan(1/239)\), then
\(\tan(2a)=5/12\), \(\tan(4a)=120/119\), and
\[
 \tan(4a-b)=
 \frac{120/119-1/239}{1+(120/119)(1/239)}=1.
\]
The bounds \(a<1/5\), \(a>1/5-1/(3\cdot5^3)\), and
\(0<b<1/239\) place \(4a-b\) in \((0,\pi/2)\), so \(4a-b=\pi/4\).

For every argument interval contained in \([-4,4]\), Horner evaluation
encloses
\[
 p_{\sin}(x)=\sum_{q=0}^{32}\frac{(-1)^q x^{2q+1}}{(2q+1)!},
 \qquad
 p_{\cos}(x)=\sum_{q=0}^{32}\frac{(-1)^q x^{2q}}{(2q)!}.
\]
The Taylor remainder bounds are
\[
 |\sin x-p_{\sin}(x)|\le\frac{4^{67}}{67!},\qquad
 |\cos x-p_{\cos}(x)|\le\frac{4^{66}}{66!}.
\]
For the first formula, take Taylor's theorem through degree \(66\);
the coefficient of degree \(66\) is zero. For the second, take it
through degree \(65\), whose last coefficient is likewise zero.
All derivatives of sine and cosine have absolute value at most one.
Adding the two symmetric rational remainder intervals produces the
required enclosures. The verifier checks the argument range before
every evaluation. All angles here lie between \(0\) and \(\pi\).

\paragraph{Bracketing and comparison.}
For each of the pairs
\[
 \mathcal C=
 \left\{(N,k):4\le N\le27,\
 0\le k<\left\lfloor\frac{N-1}{2}\right\rfloor\right\},
\]
evaluate \eqref{eq:certder} initially at \(s=1/2\) and
\(s=63/64\). The lower endpoint of the first derivative enclosure is
positive, and the upper endpoint of the second is negative.
Starting from this bracket, perform 56 bisections at exact rational
midpoints. A positive derivative replaces the left endpoint and
a negative derivative replaces the right endpoint. Every such sign
is certified by the whole derivative interval.

Let \([u_{N,k},v_{N,k}]\) be the final phase bracket.
The verifier checks its endpoint derivative signs again, evaluates
\(f_k\) over the entire bracket using \eqref{eq:certS}--\eqref{eq:certder},
and subtracts the resulting value interval from the interval for
\(b_N\). Its lower endpoint is strictly greater than \(d_N/10^{10}\).
By Lemma~\ref{lem:realroots}, the value interval contains the maximum
on the whole cell. It also verifies \(b_N>1\), every denominator
sign, and the exact index set \(\mathcal C\).
There are
\[
 |\mathcal C|=\sum_{N=4}^{27}
       \left\lfloor\frac{N-1}{2}\right\rfloor=168
\]
comparisons.

Appendix~\ref{app:code} contains the complete program.
Its output \nolinkurl{finite_rational_certificate.json} records the
rational endpoints for each derivative, value, and gap interval.
For a fixed \(N\), Table~\ref{tab:finite} gives the floor of
\(10^{10}\) times the smallest gap lower endpoint. Each lower endpoint
is strictly greater than the rational displayed in the table.
All operations and comparisons in this calculation are integer or
rational operations with the enclosures just proved.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Finite comparisons. Every noncentral left-cell gap is
strictly greater than \(d_N/10^{10}\).}
\label{tab:finite}
\begin{tabular}{rrrr}
\toprule
\(N\)&Number of cells&Smallest-gap \(k\)&\(d_N\)\\
\midrule
4 & 1 & 0 & 482613307 \\
5 & 2 & 1 & 84124351 \\
6 & 2 & 1 & 110251893 \\
7 & 3 & 2 & 22922692 \\
8 & 3 & 2 & 31136200 \\
9 & 4 & 3 & 8387403 \\
10 & 4 & 3 & 12026986 \\
11 & 5 & 4 & 3753742 \\
12 & 5 & 4 & 5621821 \\
13 & 6 & 5 & 1923607 \\
14 & 6 & 5 & 2980609 \\
15 & 7 & 6 & 1085595 \\
16 & 7 & 6 & 1728193 \\
17 & 8 & 7 & 658468 \\
18 & 8 & 7 & 1071427 \\
19 & 9 & 8 & 422364 \\
20 & 9 & 8 & 699764 \\
21 & 10 & 9 & 283285 \\
22 & 10 & 9 & 476491 \\
23 & 11 & 10 & 197058 \\
24 & 11 & 10 & 335740 \\
25 & 12 & 11 & 141300 \\
26 & 12 & 11 & 243415 \\
27 & 13 & 12 & 103951 \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Completion of the proof of Theorem \ref{thm:main}]
For \(4\le N\le27\), \eqref{eq:finiteclaim} and
symmetry exclude every noncentral cell.
Corollary \ref{cor:interior} then gives a unique
central maximum for odd \(N\), and exactly two
central symmetric maxima for even \(N\).
The derivative argument in the proof of
Corollary \ref{cor:largeconclusion}, which does
not require \(N\ge28\), places the left maximum
strictly to the right of its cell midpoint.
This proves \eqref{eq:oddloc} for these remaining
even values of \(N\), and \eqref{eq:evennorm}
is obtained by the same direct central evaluation.

For \(N=2\), \eqref{eq:definition} reduces to
\(\sin t\).  For \(N=3\), direct simplification
gives
\[
 \F_3(t)=
 \begin{cases}
  \dfrac2{\sqrt3}\sin(2t),&0\le t\le\pi/3,\\[3pt]
  \dfrac2{\sqrt3}\sin t,&\pi/3\le t\le2\pi/3,
 \end{cases}
\]
and the final cell is the reflection of the first.
The three stated maximizers and their common value
follow.  Together with Corollary
\ref{cor:largeconclusion}, this completes the proof.
\end{proof}

\section{The third- and fourth-kind norms}\label{sec:other}

For an integer \(r\ge1\), let \(\mathcal I_r^{(4)}\) be the operator
\eqref{eq:operator} with weight \(w_4(x)=\sqrt{1-x}\) and the \(r\) zeros
of \(W_r\), and let \(\mathcal I_r^{(3)}\) use weight
\(w_3(x)=\sqrt{1+x}\) and the \(r\) zeros of \(V_r\). The polynomial
conventions are
\[
 W_r(\cos\phi)=\frac{\sin((r+\tfrac12)\phi)}{\sin(\phi/2)},
 \qquad
 V_r(\cos\phi)=\frac{\cos((r+\tfrac12)\phi)}{\cos(\phi/2)}.
\]
Their degrees are \(r\), as follows from the addition formulas.
All the node weights are positive.

\begin{corollary}\label{cor:smith}
For every \(r\ge1\),
\begin{equation}\label{eq:smithnorm}
 \|\mathcal I_r^{(3)}\|
 =\|\mathcal I_r^{(4)}\|
 =\|\mathcal I_{2r}^{(2)}\|
 =\frac{2}{2r+1}\sum_{j=1}^r\tan\frac{j\pi}{2r+1}.
\end{equation}
The third-kind Lebesgue function has its unique maximum at \(x=1\),
and the fourth-kind function has its unique maximum at \(x=-1\).
\end{corollary}

The norm identity is Conjecture~2.3 of Smith \cite{Smith2006other}.
His index is the degree of the polynomial factor, so his
\(L_s^{(4)}\) and \(L_{2s+1}^{(2)}\) correspond to
\(\mathcal I_r^{(4)}\) and \(\mathcal I_{2r}^{(2)}\), with \(r=s+1\).
The following proof includes his pointwise comparison.

\begin{proof}
Put \(N=2r+1\) and \(h=\pi/N\). The fourth-kind nodes are
\(y_i=\cos(2ih)\), \(1\le i\le r\).
Writing \(\phi_i=2ih\), differentiation at a root gives
\[
 W_r'(y_i)=
 \frac{(-1)^{i+1}(r+\tfrac12)}
      {\sin\phi_i\sin(\phi_i/2)}.
\]
In fact, the numerator of \(W_r(\cos\phi)\) vanishes at \(\phi_i\),
its derivative there is \((r+\tfrac12)(-1)^i\), and
\(d/dx=-(\sin\phi)^{-1}d/d\phi\).
Thus the \(i\)-th cardinal polynomial is
\[
 \ell_i(x)=\frac{W_r(x)}{W_r'(y_i)(x-y_i)}.
\]
The weight ratio at \(x=\cos\phi\) is
\(\sin(\phi/2)/\sin(\phi_i/2)\).
Substitution in \eqref{eq:operatornorm} gives the fourth-kind
Lebesgue function
\[
 \lambda_r^{(4)}(\cos\phi)=
 \frac{|\sin((r+\tfrac12)\phi)|}{r+\tfrac12}
 \sum_{i=1}^r\frac{\sin\phi_i}{|\cos\phi-\cos\phi_i|},
\]
with continuous values at the nodes. Set
\[
 \mathcal H_r(t)=\lambda_r^{(4)}(\cos(2t))
 =\frac{2|\sin Nt|}{N}
       \sum_{i=1}^r\frac{\sin(2ih)}{|\cos(2t)-\cos(2ih)|},
 \qquad 0\le t\le\pi/2.
\]

To compare this with \(\F_N(t)\), put
\(u=\cos t\ge0\) and \(a_i=\cos(ih)>0\).
Pair the \(i\)-th and \((N-i)\)-th summands of \(\F_N\).
Before multiplication by \(|\sin Nt|/N\), this pair is
\[
 \sin(ih)\left(\frac1{|u-a_i|}+\frac1{u+a_i}\right).
\]
The corresponding summand of \(\mathcal H_r\), with the same
common factor removed, is
\[
 \frac{2\sin(2ih)}{|\cos(2t)-\cos(2ih)|}
 =\frac{2a_i\sin(ih)}{|u^2-a_i^2|}.
\]
If \(t>ih\), then \(u<a_i\), and the two expressions agree.
If \(t<ih\), their difference is
\[
 \frac{2\sin(ih)(u-a_i)}{u^2-a_i^2}
 =\frac{2\sin(ih)}{u+a_i}.
\]
Consequently,
\begin{equation}\label{eq:smithcomparison}
 \F_N(t)-\mathcal H_r(t)=
 \frac{2|\sin Nt|}{N}
 \sum_{\substack{1\le i\le r\\ih>t}}
       \frac{\sin(ih)}{\cos t+\cos(ih)}\ge0 .
\end{equation}
The formula extends to every node by continuity. It also holds at
zero, where both functions vanish. For \(rh\le t\le\pi/2\)
the sum is empty, so \(\mathcal H_r(t)=\F_N(t)\).
In particular,
\[
 \F_N(\pi/2)=\mathcal H_r(\pi/2)
 \le\max_{0\le t\le\pi/2}\mathcal H_r(t)
 \le\max_{0\le t\le\pi}\F_N(t)=\F_N(\pi/2),
\]
where the last equality is Theorem~\ref{thm:main} for odd \(N\).
The central evaluation \eqref{eq:evennorm}, also valid for \(N=3\),
gives the second-kind and fourth-kind equalities in
\eqref{eq:smithnorm}. If \(r\ge2\), the unique maximizing point
of \(\F_N\) is \(\pi/2\); \eqref{eq:smithcomparison} therefore
places the unique maximum of \(\lambda_r^{(4)}\) at \(x=-1\).

The third-kind nodes are \(\cos((2i-1)h)\), \(1\le i\le r\).
They are the negatives of the fourth-kind nodes, because
\(-\cos(2ih)=\cos((N-2i)h)\).
For the reflection isometry \(Jf(x)=f(-x)\), the weights satisfy
\(w_3(x)=w_4(-x)\), and the interpolation formula gives
\[
 \mathcal I_r^{(3)}=J\mathcal I_r^{(4)}J.
\]
This proves the remaining norm equality and reflects the unique
maximum to \(x=1\).

For \(r=1\), the fourth-kind node is \(-1/2\) and
\[
 (\mathcal I_1^{(4)}f)(x)
 =\sqrt{\frac{2(1-x)}3}\,f(-1/2).
\]
Its Lebesgue function is strictly decreasing, with maximum
\(2/\sqrt3\) at \(x=-1\). The third-kind conclusion follows by
reflection. This also agrees with
\((2/3)\tan(\pi/3)=2/\sqrt3\).
\end{proof}

\section{Location asymptotics}\label{sec:sharp}

We refine the location of the left maximum for even \(N\).
All limits in this section are taken through even integers, and all
logarithms are natural. Write
\[
 \gamma=\lim_{m\to\infty}\left(\sum_{j=1}^{m}\frac1j-\log m\right),
 \qquad \zeta(3)=\sum_{j=1}^{\infty}\frac1{j^3},
 \qquad
 L_N=\log N+\gamma+\log\frac4\pi-\frac{14\zeta(3)}{\pi^2}.
\]

\begin{theorem}\label{thm:sharp}
The left global maximizer in Theorem~\ref{thm:main} satisfies
\begin{equation}\label{eq:sharp_location}
 t_N=\frac\pi2-\frac\pi{2N}
      +\frac{\pi}{4N^3L_N}
      +O\!\left(\frac1{N^5\log N}\right).
\end{equation}
\end{theorem}

\begin{proof}
Put \(m=N/2\), \(k=m-1\), and
\[
 t(s)=\frac\pi2-(1-s)h,\qquad
 G_N(s)=\F_N(t(s)),\qquad 0\le s\le1.
\]
For \(0<s<1\), the decomposition~\eqref{eq:decomposition} reads
\begin{equation}\label{eq:sharp_decomposition}
 G_N(s)=\frac{\sin\pi s}{N}
              \{C_N(s)-R_k(t(s))\}.
\end{equation}
Write \(t_N=t(1/2+\delta_N)\).
Theorem~\ref{thm:main} gives \(0<\delta_N=O(N^{-2})\).
Thus the interval joining \(1/2\) to \(1/2+\delta_N\) is contained
in \(J=[1/4,3/4]\) for sufficiently large \(N\).

For functions on \(J\), the notation
\(E_N=O_{C^3(J)}(N^{-2})\) means that
\[
 \max_{0\le q\le3}\sup_{s\in J}|E_N^{(q)}(s)|\le C N^{-2}
\]
for a constant \(C\) independent of \(N\).
Define
\[
 A(s)=\gamma+\frac1s+
       \sum_{r=1}^{\infty}\left(\frac1{r+s}-\frac1r\right),
 \qquad H_N(s)=\sum_{r=0}^{N-1}\frac1{r+s}.
\]
The series for \(A\) and its first three derivatives converge
uniformly on \(J\): its summands are \(O(r^{-2})\), and the
derivatives of orders \(q\ge1\) are \(O(r^{-q-1})\).

We first prove
\begin{equation}\label{eq:sharp_profile}
 G_N(s)=\frac{\sin\pi s}{\pi}
 \{2\log N+A(s)+A(1-s)-2\log\pi\}
 +O_{C^3(J)}(N^{-2}).
\end{equation}
The exact tail relation is
\begin{align}
 H_N(s)+H_N(1-s)
 ={}&2\sum_{j=1}^{N-1}\frac1j+A(s)+A(1-s)-2\gamma\notag\\
 &-\sum_{r=N}^{\infty}
 \left(\frac1{r+s}+\frac1{r+1-s}-\frac2r\right).
 \label{eq:sharp_harmonic_tail}
\end{align}
Indeed, this follows by separating the first \(N-1\) terms in
the two series defining \(A\). The identity
\[
 \frac1{r+s}=\frac1r-\frac{s}{r^2}
             +\frac{s^2}{r^2(r+s)}
\]
and its version with \(s\) replaced by \(1-s\) give
\[
 \frac1{r+s}+\frac1{r+1-s}-\frac2r
 =-\frac1{r^2}+O_{C^3(J)}(r^{-3}).
\]
The rational remainders and their first three derivatives have
the stated bounds uniformly on \(J\). Summing them gives a tail
of \(-N^{-1}+O_{C^3(J)}(N^{-2})\).
Also,
\[
 \sum_{j=1}^{N-1}\frac1j
 =\log N+\gamma-\frac1{2N}+O(N^{-2}).
\]
To obtain the latter estimate directly, use
\[
 \gamma=\sum_{r=1}^{\infty}
       \left(\frac1r-\log\left(1+\frac1r\right)\right),
 \qquad
 \frac1r-\log\left(1+\frac1r\right)
 =\frac1{2r^2}+O(r^{-3}),
\]
and \(\sum_{r=N}^{\infty}r^{-2}=N^{-1}+O(N^{-2})\),
which follows by comparison with the integral of \(x^{-2}\).
The terms of order \(N^{-1}\) in
\eqref{eq:sharp_harmonic_tail} cancel. Hence
\begin{equation}\label{eq:sharp_shifted_harmonic}
 H_N(s)+H_N(1-s)
 =2\log N+A(s)+A(1-s)+O_{C^3(J)}(N^{-2}).
\end{equation}

Set
\[
 g(x)=\cot\frac{\pi x}{2}-\frac2{\pi x},
\]
using its removable value at zero. The function \(g\) is smooth
on \([0,1]\), and the definition of \(C_N\) gives
\[
 \frac{C_N(s)}N
 =\frac{H_N(s)+H_N(1-s)}\pi+K_N(s),
\]
where
\[
 K_N(s)=\frac1{2N}\sum_{r=0}^{N-1}
 \left\{g\left(\frac{r+s}{N}\right)
       +g\left(\frac{r+1-s}{N}\right)\right\}.
\]
Put \(u_r=(r+1/2)/N\) and \(d=(s-1/2)/N\). Each averaged
pair in this sum is
\[
 E_r(s)=\frac{g(u_r+d)+g(u_r-d)}2.
\]
Taylor's theorem gives \(E_r(s)-g(u_r)=O(N^{-2})\). Moreover,
\[
\begin{aligned}
 E_r'(s)&=\frac{g'(u_r+d)-g'(u_r-d)}{2N}=O(N^{-2}),\\
 E_r''(s)&=\frac{g''(u_r+d)+g''(u_r-d)}{2N^2}=O(N^{-2}),\\
 E_r'''(s)&=\frac{g'''(u_r+d)-g'''(u_r-d)}{2N^3}=O(N^{-3}).
\end{aligned}
\]
All constants are uniform in \(r,s\), since the arguments lie
in \([0,1]\). The composite midpoint estimate now yields
\begin{equation}\label{eq:sharp_regular_sum}
 K_N(s)=\int_0^1g(x)\,\mathrm dx+O_{C^3(J)}(N^{-2})
       =\frac2\pi\log\frac2\pi+O_{C^3(J)}(N^{-2}).
\end{equation}
For the midpoint estimate, Taylor expansion about the center
of each interval of length \(1/N\) gives an integral error at
most \(\|g''\|_\infty/(24N^3)\); summing proves the required
\(O(N^{-2})\) bound. The integral in
\eqref{eq:sharp_regular_sum} follows from the primitive
\((2/\pi)[\log\sin(\pi x/2)-\log x]\).
Consequently,
\begin{equation}\label{eq:sharp_C}
 \frac{C_N(s)}N
 =\frac{2\log N+A(s)+A(1-s)}\pi
  +\frac2\pi\log\frac2\pi+O_{C^3(J)}(N^{-2}).
\end{equation}

For the central correction put
\[
 \beta_N(s)=\sin t(s)=\cos((1-s)h),\qquad
 \mathcal R_N(b)=\frac1N\left\{\frac1b+
 2\sum_{j=1}^{m-1}\frac{\cos(jh)}{b+\sin(jh)}\right\}.
\]
Thus \(R_k(t(s))/N=\mathcal R_N(\beta_N(s))\).
For \(N\ge4\) and \(0\le s\le1\),
\(\beta_N(s)\ge\cos h\ge1/\sqrt2\).
The derivatives \(\mathcal R_N^{(q)}(b)\), \(0\le q\le3\), are uniformly
bounded on \([1/\sqrt2,1]\): each denominator is bounded away
from zero, and the factor \(1/N\) compensates for the number
of summands. Direct differentiation gives, uniformly in \(s\),
\[
 \beta_N-1=O(h^2),\quad \beta_N'=O(h^2),\quad
 \beta_N''=O(h^2),\quad \beta_N'''=O(h^4).
\]
The mean value theorem for the zeroth derivative and the
chain rule for the other three derivatives therefore give
\begin{equation}\label{eq:sharp_composition}
 \mathcal R_N(\beta_N(s))-\mathcal R_N(1)=O_{C^3([0,1])}(h^2).
\end{equation}
Let \(f(x)=\cos x/(1+\sin x)\). Since
\(f(0)=1\), \(f(\pi/2)=0\), and
\(\int_0^{\pi/2}f(x)\,\mathrm dx=\log2\),
\(\mathcal R_N(1)\) is \(2/\pi\) times the composite trapezoidal sum
for this integral, with mesh \(h\). Its error is \(O(h^2)\).
Indeed, on each subinterval of length \(h\), the difference
between \(f\) and its linear interpolant is bounded in absolute
value by \(\|f''\|_\infty(x-a)(a+h-x)/2\).
Integration and summation give a bound of
\((\pi/2)h^2\|f''\|_\infty/12\).
Together with \eqref{eq:sharp_composition}, this proves
\begin{equation}\label{eq:sharp_R}
 \frac{R_k(t(s))}N=\frac{2\log2}\pi
                  +O_{C^3([0,1])}(N^{-2}).
\end{equation}
Substituting \eqref{eq:sharp_C} and \eqref{eq:sharp_R} into
\eqref{eq:sharp_decomposition} proves
\eqref{eq:sharp_profile}.

At the midpoint,
\[
 A(1/2)=\gamma+2\log2,\qquad A''(1/2)=14\zeta(3).
\]
The first identity follows from
\[
 H_N(1/2)=2\sum_{j=1}^{2N}\frac1j-\sum_{j=1}^{N}\frac1j
\]
and \eqref{eq:sharp_shifted_harmonic}; the second follows from
\[
 A''(1/2)=2\sum_{r=0}^{\infty}(r+1/2)^{-3}
         =16(1-2^{-3})\zeta(3).
\]
The controlled expansion \eqref{eq:sharp_profile} can now be
differentiated twice. It gives
\begin{align}
 G_N(1/2)&=\frac2\pi
       \left(\log N+\gamma+\log\frac4\pi\right)+O(N^{-2}),
       \label{eq:sharp_midvalue}\\
 G_N''(1/2)&=-2\pi
       \left(\log N+\gamma+\log\frac4\pi\right)
       +\frac{28\zeta(3)}\pi+O(N^{-2})\notag\\
       &=-2\pi L_N+O(N^{-2}).
       \label{eq:sharp_curvature}
\end{align}
Uniformly on \(J\), the same expansion gives
\begin{equation}\label{eq:sharp_uniform_derivatives}
 G_N''(s)=-2\pi\log N\sin\pi s+O(1),\qquad
 \sup_{s\in J}|G_N'''(s)|=O(\log N).
\end{equation}

It remains to calculate the smaller midpoint slope. Put
\(t_0=\pi/2-h/2\), \(b=\cos(h/2)\), and
\[
 q_b(x)=\frac{\cos x}{(b+\sin x)^2},\qquad
 x_*=kh=\pi/2-h.
\]
All required derivatives of \(q_b\) are uniformly bounded for
\(1/\sqrt2\le b\le1\), \(0\le x\le\pi/2\).
Since \(q_b(0)=b^{-2}\), the trapezoidal estimate just proved
gives
\begin{align}
 b^{-2}+2\sum_{j=1}^{k}q_b(jh)
 &=\frac2h\int_0^{x_*}q_b(x)\,\mathrm dx+q_b(x_*)+O(h)
   \notag\\
 &=\frac1h+O(h).
 \label{eq:sharp_slope_sum}
\end{align}
The extra term \(q_b(x_*)\) appears because the right endpoint
has full weight in the original sum. Here
\[
 \int_0^{x_*}q_b(x)\,\mathrm dx
 =\frac1b-\frac1{b+\cos h}=\frac12+O(h^2),
 \qquad
 q_b(x_*)=\frac{\sin h}{(b+\cos h)^2}=O(h),
\]
which proves the last equality in \eqref{eq:sharp_slope_sum}.
By \eqref{eq:Rderivative} and \(\cos t_0=\sin(h/2)\),
\[
 -R_k'(t_0)
 =\sin(h/2)\left(b^{-2}+2\sum_{j=1}^{k}q_b(jh)\right)
 =\frac12+O(h^2).
\]
The symmetry \(C_N(s)=C_N(1-s)\) gives \(C_N'(1/2)=0\),
so differentiation of \eqref{eq:sharp_decomposition} yields
\begin{equation}\label{eq:sharp_slope}
 G_N'(1/2)=-\frac hN R_k'(t_0)
          =\frac\pi{2N^2}+O(N^{-4}).
\end{equation}

For sufficiently large \(N\),
\eqref{eq:sharp_uniform_derivatives} implies
\(G_N''(s)\le-c\log N\) on \(J\), with \(c>0\).
Since \(G_N'(1/2+\delta_N)=0\), the mean value theorem and
\eqref{eq:sharp_slope} improve the preliminary bound to
\[
 \delta_N=O\!\left(\frac1{N^2\log N}\right).
\]
Taylor's theorem for \(G_N'\), with the third-derivative bound
in \eqref{eq:sharp_uniform_derivatives}, gives
\[
 0=G_N'(1/2)+G_N''(1/2)\delta_N
                +O(\log N\,\delta_N^2).
\]
Substitution of \eqref{eq:sharp_curvature} and
\eqref{eq:sharp_slope} gives
\[
 2\pi L_N\delta_N
 =\frac\pi{2N^2}+O(N^{-4})+O(N^{-2}\delta_N)
                     +O(\log N\,\delta_N^2).
\]
Because \(L_N/\log N\to1\), division by \(2\pi L_N\)
shows that the three errors contribute, respectively,
\[
 O\!\left(\frac1{N^4\log N}\right),\qquad
 O\!\left(\frac1{N^4\log^2N}\right),\qquad
 O\!\left(\frac1{N^4\log^2N}\right).
\]
It follows that
\[
 \delta_N=\frac1{4N^2L_N}
           +O\!\left(\frac1{N^4\log N}\right).
\]
Finally, \(t_N=\pi/2-h/2+h\delta_N\), which proves
\eqref{eq:sharp_location}.
\end{proof}

\appendix
\section{Finite verifier}\label{app:code}

Save the following program as \texttt{verify\_mason\_rational.py}.
It writes all rational enclosures to
\nolinkurl{finite_rational_certificate.json} and the table to
\nolinkurl{finite_rational_summary.csv}.
The accompanying Sage entry point, placed in the same directory, is
\begin{lstlisting}[language=Python]
# SageMath entry point.  Run: sage verify_mason_finite.sage
# The exact rational kernel uses only the Python standard library, so that it
# can also be checked independently with python3 verify_mason_rational.py.
# runpy executes the .py source without Sage's preparser changing its integers.
from pathlib import Path
import runpy
import sys
runpy.run_path(str(Path(sys.argv[0]).resolve().with_name("verify_mason_rational.py")), run_name="__main__")
\end{lstlisting}
Run \texttt{sage verify\_mason\_finite.sage}.
The same integer computation can be run with
\texttt{python3 verify\_mason\_rational.py}.

\begin{lstlisting}[language=Python,basicstyle=\ttfamily\scriptsize]
from __future__ import annotations

import argparse
from datetime import datetime, timezone
from fractions import Fraction
import hashlib
import json
from math import factorial
from pathlib import Path
import sys
import time


def require(condition, message):
    if not condition:
        raise ArithmeticError(message)


def ceildiv(a, b):
    return -((-a) // b)


class Interval:
    """[lo/scale, hi/scale], rounded outwards by exact integer division."""
    __slots__ = ('lo', 'hi')
    bits = 160
    scale = 1 << bits

    def __init__(self, lo, hi=None):
        self.lo = int(lo)
        self.hi = int(lo if hi is None else hi)
        require(self.lo <= self.hi, 'Reversed interval')

    @classmethod
    def rational(cls, q):
        q = Fraction(q)
        return cls(q.numerator * cls.scale // q.denominator,
                   ceildiv(q.numerator * cls.scale, q.denominator))

    @classmethod
    def hull(cls, lo, hi):
        require(Fraction(lo) <= Fraction(hi), 'Reversed rational hull')
        return cls(cls.rational(lo).lo, cls.rational(hi).hi)

    @classmethod
    def coerce(cls, x):
        return x if isinstance(x, cls) else cls.rational(x)

    def __add__(self, other):
        other = self.coerce(other)
        return Interval(self.lo + other.lo, self.hi + other.hi)

    __radd__ = __add__

    def __neg__(self):
        return Interval(-self.hi, -self.lo)

    def __sub__(self, other):
        return self + (-self.coerce(other))

    def __rsub__(self, other):
        return self.coerce(other) - self

    def __mul__(self, other):
        other = self.coerce(other)
        products = (self.lo * other.lo, self.lo * other.hi,
                    self.hi * other.lo, self.hi * other.hi)
        return Interval(min(products) // self.scale,
                        ceildiv(max(products), self.scale))

    __rmul__ = __mul__

    def reciprocal(self):
        require(self.lo > 0 or self.hi < 0, 'Division interval contains zero')
        square_scale = self.scale * self.scale
        return Interval(square_scale // self.hi,
                        ceildiv(square_scale, self.lo))

    def __truediv__(self, other):
        return self * self.coerce(other).reciprocal()

    def __rtruediv__(self, other):
        return self.coerce(other) / self

    def record(self):
        return {'lower_rational': str(Fraction(self.lo, self.scale)),
                'upper_rational': str(Fraction(self.hi, self.scale))}


def arctangent_bounds(d, terms):
    """Alternating-series enclosure for arctan(1/d), d>=2."""
    require(d >= 2 and terms >= 1, 'Invalid arctangent arguments')
    total = sum((Fraction((-1)**k, (2*k+1) * d**(2*k+1))
                 for k in range(terms)), Fraction(0))
    next_term = Fraction((-1)**terms, (2*terms+1) * d**(2*terms+1))
    return min(total, total + next_term), max(total, total + next_term)


def pi_bounds():
    """Machin: pi = 16 arctan(1/5) - 4 arctan(1/239)."""
    a, b = arctangent_bounds(5, 40)
    c, d = arctangent_bounds(239, 40)
    lo, hi = 16*a - 4*d, 16*b - 4*c
    require(Fraction(3) < lo < hi < Fraction(4), 'Invalid pi enclosure')
    return Interval.hull(lo, hi)


class Trigonometry:
    """Taylor polynomials through degrees 65 (sin) and 64 (cos)."""
    def __init__(self):
        self.degree_index = 32
        m = self.degree_index
        self.sin_coeff = [Interval.rational(Fraction((-1)**k, factorial(2*k+1)))
                          for k in range(m+1)]
        self.cos_coeff = [Interval.rational(Fraction((-1)**k, factorial(2*k)))
                          for k in range(m+1)]
        self.sin_error = Fraction(4**(2*m+3), factorial(2*m+3))
        self.cos_error = Fraction(4**(2*m+2), factorial(2*m+2))
        self.pi = pi_bounds()

    def sincos(self, x):
        x = Interval.coerce(x)
        require(-4*Interval.scale <= x.lo <= x.hi <= 4*Interval.scale,
                'Taylor argument exceeds [-4,4]')
        x2 = x*x
        sine, cosine = self.sin_coeff[-1], self.cos_coeff[-1]
        for k in range(self.degree_index-1, -1, -1):
            sine = sine*x2 + self.sin_coeff[k]
            cosine = cosine*x2 + self.cos_coeff[k]
        sine = x*sine + Interval.hull(-self.sin_error, self.sin_error)
        cosine = cosine + Interval.hull(-self.cos_error, self.cos_error)
        return sine, cosine

    def sincos_pi(self, x):
        return self.sincos(self.pi * Interval.coerce(x))


class OriginalKernel:
    def __init__(self, N, trig):
        self.N, self.trig = N, trig
        self.nodes = [None] + [trig.sincos_pi(Fraction(j,N))
                              for j in range(1,N)]

    def evaluate(self, k, phase, derivative=False):
        N = self.N
        phase = Interval.coerce(phase)
        require(0 < phase.lo <= phase.hi < Interval.scale,
                'Phase must lie strictly within (0,1)')
        st, ct = self.trig.sincos_pi((k+phase)/N)
        ss, cs = self.trig.sincos_pi(phase)
        S, Sp = Interval.rational(0), Interval.rational(0)
        for j in range(1,N):
            sj, cj = self.nodes[j]
            d = ct-cj
            sign = -1 if j <= k else 1
            denominator = sign*d
            require(denominator.lo > 0,
                    f'Denominator sign undecided: N={N}, k={k}, j={j}')
            S = S + sj/denominator
            if derivative:
                Sp = Sp + sign*sj*st/(d*d)
        value = ss*S/N
        if derivative:
            return value, cs*S + ss*Sp/N
        return value


def verify_cell(kernel, k, center, iterations):
    N = kernel.N
    lo, hi = Fraction(1,2), Fraction(63,64)
    _, dl = kernel.evaluate(k, lo, derivative=True)
    _, dr = kernel.evaluate(k, hi, derivative=True)
    require(dl.lo > 0, f'Initial left derivative not positive: N={N}, k={k}')
    require(dr.hi < 0, f'Initial right derivative not negative: N={N}, k={k}')
    for step in range(iterations):
        mid = (lo+hi)/2
        _, dm = kernel.evaluate(k, mid, derivative=True)
        if dm.lo > 0:
            lo = mid
        elif dm.hi < 0:
            hi = mid
        else:
            raise ArithmeticError(f'Undecided derivative: N={N}, k={k}, step={step}')
    _, dl = kernel.evaluate(k, lo, derivative=True)
    _, dr = kernel.evaluate(k, hi, derivative=True)
    require(dl.lo > 0 and dr.hi < 0,
            f'Final derivative bracket failure: N={N}, k={k}')
    require(0 < lo < hi < 1, f'Invalid final bracket: N={N}, k={k}')
    maximum = kernel.evaluate(k, Interval.hull(lo, hi))
    gap = center-maximum
    require(gap.lo > 0, f'Whole-cell comparison failure: N={N}, k={k}')
    return {'N': N, 'cell_k': k, 'phase_lo': str(lo), 'phase_hi': str(hi),
            'phase_width': str(hi-lo), 'derivative_left': dl.record(),
            'derivative_right': dr.record(), 'whole_bracket_value': maximum.record(),
            'central_midpoint': center.record(), 'central_minus_bracket': gap.record()}


def main():
    parser = argparse.ArgumentParser(description=__doc__)
    parser.add_argument('--outdir', type=Path, default=Path(__file__).resolve().parent)
    args = parser.parse_args()
    start = time.monotonic()
    iterations = 56
    trig = Trigonometry()
    records, summaries = [], []
    expected = {(N,k) for N in range(4,28) for k in range((N-1)//2)}
    require(len(expected) == 168, 'Incorrect expected cell count')
    for N in range(4,28):
        kernel = OriginalKernel(N,trig)
        kc = (N-1)//2
        center = kernel.evaluate(kc, Fraction(1,2))
        require(center.lo > Interval.scale, f'Central value not >1: N={N}')
        current = [verify_cell(kernel,k,center,iterations) for k in range(kc)]
        records.extend(current)
        smallest = min(current, key=lambda c:
                       Fraction(c['central_minus_bracket']['lower_rational']))
        lower = Fraction(smallest['central_minus_bracket']['lower_rational'])
        bound_integer = (10**10 * lower.numerator)//lower.denominator
        require(bound_integer > 0, f'Nonpositive table entry: N={N}')
        require(Fraction(bound_integer, 10**10) < lower,
                f'Table entry is not a strict lower bound: N={N}')
        summaries.append({'N':N, 'number_of_cells':kc,
                          'smallest_gap_cell':smallest['cell_k'],
                          'd_N':bound_integer,
                          'gap_lower_rational':str(lower)})
        print(f'N={N}: {kc} cells; gap > {bound_integer}/10000000000',flush=True)
    observed = {(c['N'],c['cell_k']) for c in records}
    require(observed == expected and len(records) == len(expected),
            'Missing or repeated cells')
    common = Fraction(103951,10**10)
    require(all(Fraction(c['central_minus_bracket']['lower_rational']) > common
                for c in records), 'Advertised common gap not established')
    args.outdir.mkdir(parents=True,exist_ok=True)
    certificate = {
        'title':'Mason-Elliott finite comparison certificate by exact rational arithmetic',
        'generated_utc':datetime.now(timezone.utc).isoformat(),
        'verifier_sha256':hashlib.sha256(Path(__file__).read_bytes()).hexdigest(),
        'runtime':sys.version,
        'arithmetic':'Python integers with outward dyadic rounding; exact Fraction inputs',
        'dyadic_denominator_bits':Interval.bits,
        'arctangent_terms':40,
        'sin_taylor_degree':65,'cos_taylor_degree':64,
        'sin_uniform_remainder_bound':str(trig.sin_error),
        'cos_uniform_remainder_bound':str(trig.cos_error),
        'pi_enclosure':trig.pi.record(),
        'dyadic_bisections_per_cell':iterations,
        'range_N':[4,27],'total_cells':len(records),
        'all_checks_passed':True,
        'common_strict_gap_lower_bound':str(common),
        'analytic_input':'Strict logarithmic concavity of each positive cell branch in x=cos(theta).',
        'summaries':summaries,'cells':records,
    }
    (args.outdir/'finite_rational_certificate.json').write_text(
        json.dumps(certificate,indent=2)+'\n',encoding='utf-8')
    csv = 'N,number_of_cells,smallest_gap_cell,d_N\n' + ''.join(
        f"{s['N']},{s['number_of_cells']},{s['smallest_gap_cell']},{s['d_N']}\n"
        for s in summaries)
    (args.outdir/'finite_rational_summary.csv').write_text(csv,encoding='utf-8')
    print('PASS: exactly 168 cells, N=4,...,27; every gap > 103951/10000000000.')
    print(f'Elapsed seconds (timing only): {time.monotonic()-start:.3f}')


if __name__ == '__main__':
    main()
\end{lstlisting}

\EndProofPart
\BeginProofPart{The Stahl--Nuttall and Gonchar--Chudnovskies conjectures}{snc}
\NewCommandCopy{\OriginalLabel}{\label}
\NewCommandCopy{\OriginalRef}{\ref}
\newcommand{\IfSharedLabel}[3]{%
  \def\CurrentLabelKey{#1}%
  \def\SharedLabelKey{thm:main}%
  \ifx\CurrentLabelKey\SharedLabelKey
    #2%
  \else
    #3%
  \fi
}
\renewcommand{\label}[1]{%
  \IfSharedLabel{#1}{\OriginalLabel{sn:thm:main}}{\OriginalLabel{#1}}%
}
\renewcommand{\ref}[1]{%
  \IfSharedLabel{#1}{\OriginalRef{sn:thm:main}}{\OriginalRef{#1}}%
}
\section{Introduction}

The diagonal Pad\'e approximants of an analytic germ match its Taylor expansion by rational functions of increasing degree. Their poles reflect the singularities and cuts of analytic continuation, but some poles may instead move through a region where the limiting branch is regular. Such poles are called \emph{spurious}. Their usual local manifestation is a pole accompanied by a nearby zero; the two points may coalesce while the approximants converge in capacity.

Nuttall's work on meromorphic functions \cite{Nuttall70} established an early convergence result in measure. Nuttall and Singh \cite{NS77} subsequently developed the relation between Pad\'e approximation and non-Hermitian orthogonality on systems of arcs. Nuttall's study of diagonal Hermite--Pad\'e polynomials \cite{Nuttall84} placed these questions in a broader asymptotic framework. Stahl's extremal-domain theory \cite{Stahl85a,Stahl85b} identifies a canonical domain of single-valued meromorphic continuation by minimizing the logarithmic capacity of its complement. His convergence theorem gives convergence in capacity of the full diagonal sequence in that domain; see \cite[Theorems 2.2--2.4]{Stahl96} and \cite{Stahl97capacity}.

Capacity convergence permits exceptional sets of small capacity and consequently permits poles within the convergence domain. Under Stahl's general hypotheses, the spurious-pole count $k_n$ satisfies $k_n/n\to0$ \cite[Theorem 2.6]{Stahl96}. The further question is whether algebraicity bounds $k_n$ independently of the approximation index. Stahl \cite[p.~134]{Stahl96} explicitly attributes this boundedness question to Nuttall's work \cite{Nuttall84}. It also appears in Stahl's conjecture papers \cite{Stahl97conjectures,Stahl98} and is recorded as Conjecture~6.13 in the survey of Aptekarev, Buslaev, Mart\'inez-Finkelshtein and Suetin \cite[p.~1094]{ABMS11}: for a fixed algebraic germ there should be a constant bounding the number of spurious poles of every diagonal Pad\'e approximant, with multiplicities.

The term spurious has an asymptotic meaning. In Stahl's definition \cite[Definition 2.2]{Stahl96}, a sequence of poles is spurious if it approaches a point where the approximants converge locally in capacity to an analytic function. At a pole of the limiting function, the excess multiplicity above the order of that pole is spurious. We formulate the result using actual pole divisors, retaining the genuine multiplicities and choosing one exceptional divisor at each original index.

Stahl proved the boundedness conjecture for hyperelliptic functions \cite[Theorem 3.1(ii)]{Stahl96}. Suetin \cite{Suetin00} developed uniform convergence and the associated divisor analysis in that setting. Aptekarev and Yattselev \cite{AY15} proved strong asymptotics for functions with branch points in general position. Yattselev \cite{Yattselev15} treated analytic nonvanishing weights on algebraic $S$-contours, with the asymptotic formulas stated on the index sets specified by the relevant divisors. Aptekarev and Yattselev \cite{AY22} subsequently proved the Gonchar--Chudnovskies bound on Pad\'e block lengths under their general-position and boundary-weight hypotheses \cite[Corollary 5.1]{AY22}. Their spurious-pole estimate under these hypotheses applies to an index subsequence with bounded gaps \cite[Corollary 6.1]{AY22}. The theorem below applies to each fixed complex algebraic germ and to its full original diagonal sequence.

Our proof uses a complementary surface in $\PP\times\PP$. The construction is based on the orientation-reversal argument in Pejkovi\'c \cite[proof of Theorem 5.3]{Pejkovic26}. We remove the selected branch over a bordered region and attach the oppositely oriented graph of the rational approximant over its complement. We give an explicit annulus along each boundary component, smooth the retained singularities relative to the rational graph, and resolve the remaining intersections. Local intersection numbers then determine both the genus and the homology class. The smooth minimum-genus theorem of Ruberman \cite{Ruberman96}, in the form proved by Li and Li \cite[Theorem 1]{LiLi97}, yields a divisor inequality. The Pad\'e interpolation condition cancels the varying degree in this inequality.

We extend this construction to regions with several boundary components and to singular defining curves, and compute the contributions of the selected branch's poles. The divisor calculation retains the common factors and degree defects of the original Pad\'e pair. Capacity convergence supplies suitable boundaries, and a compact exhaustion gives the exceptional divisors.

\subsection{The main theorem}

Move the expansion point to infinity, and let $f$ be a nonrational algebraic germ holomorphic there. Let
\[
 F(z,y)\in\C[z,y],\qquad b=\deg_y F\ge2,\qquad H=\deg_z F\ge1,
\]
be its irreducible defining equation. Let $C\subset\PP_z\times\PP_y$ be the closure of $F=0$, let $g$ be the genus of its normalization, and let $\delta_C$ be the sum of its local delta invariants. Thus
\begin{equation}\label{eq:genus-delta-intro}
 (b-1)(H-1)=g+\delta_C.
\end{equation}
Let $D$ be the canonical maximal Stahl domain of $f$, and put $\Delta=\PP\setminus D$. Write $\Pi_f$ for the pole divisor of the selected branch in $D$ and $P_D=\deg\Pi_f$. At a point of this branch, let $\kappa_x$ be its intersection multiplicity with the union of the remaining local branches of $C$. At a smooth point with no other branch put $\kappa_x=0$. Define
\begin{equation}\label{eq:kappa-D}
 \kappa_D=\sum_{x\text{ on the selected branch over }D}\kappa_x,
 \qquad
 B_f=2(b-1)H-2-2\kappa_D.
\end{equation}
The sum includes points over infinity and points where $f$ has a pole. Section~\ref{sec:algebraic} gives the local-coordinate definitions and proves
\begin{equation}\label{eq:budget-positive}
 B_f=2g+2(\delta_C-\kappa_D)+2b-4\ge0.
\end{equation}

Let $r_n=[n/n]_f$ be the reduced rational approximant at the original diagonal index $n$, and let $R_n$ be its actual pole divisor on the sphere. A divisor inequality means an inequality of the multiplicity at every point. We use the chordal metric
\[
 \chi(u,v)=\frac{|u-v|}{\sqrt{1+|u|^2}\sqrt{1+|v|^2}}
\]
with its continuous extension to the sphere, and the spherical distance $d_\sph(u,v)=2\arcsin\chi(u,v)$. The notation $B_\sph(a,\varepsilon)$ denotes the open spherical ball. A supremum of nonnegative errors over an empty set is taken to be zero.

\begin{theorem}\label{thm:main}
For all sufficiently large original indices $n$, there are effective divisors $G_n,E_n$ such that
\begin{equation}\label{eq:divisor-main}
 G_n+E_n\le R_n,\qquad \deg G_n=P_D,\qquad
 G_n\longrightarrow\Pi_f,\qquad \deg E_n\le B_f.
\end{equation}
The convergence of $G_n$ is convergence as a multiset, including multiplicities. The remaining poles satisfy
\begin{equation}\label{eq:escape-main}
 \max_{a\in\supp(R_n-G_n-E_n)}d_\sph(a,\Delta)\longrightarrow0,
\end{equation}
where the maximum over an empty set is zero.
There is one nonincreasing sequence $\varepsilon_n\to0$ such that, for every compact $K\Subset D$,
\begin{equation}\label{eq:uniform-main}
 \sup_{z\in K\setminus\bigcup_{a\in\supp E_n}B_\sph(a,\varepsilon_n)}
 \chi(r_n(z),f(z))\longrightarrow0.
\end{equation}
For each fixed $K\Subset D$, the copies in $E_n$ lying in $K$ admit injective pairings with actual zeros of $r_n$ on the sphere, with multiplicities, such that the largest pairing distance tends to zero.
\end{theorem}

\begin{corollary}[Stahl--Nuttall boundedness]\label{cor:SN}
For every complex algebraic germ holomorphic at its expansion point, the number of classical spurious poles of its diagonal Pad\'e approximants is bounded by a constant depending only on the germ. Multiplicities are counted, and every original diagonal index is included.
\end{corollary}

For a nonrational germ, $B_f$ is an explicit bound on the eventual exceptional multiplicity. A finite enlargement covers the initial indices. Rational germs are treated in Lemma~\ref{lem:rational}. The proof of the original asymptotic formulation, including the maximal-domain argument, is given in Section~\ref{sec:classical}.

The same geometric inequality also gives a contact estimate. If $c_\infty$ is the selected branch's intersection number with the remaining local branches at infinity, then every reduced rational function $r=P/Q$ finite at infinity satisfies
\begin{equation}\label{eq:contact-intro}
 \ord_\infty(f-r)
 \le 2\deg Q+\max\{c_\infty,\,2(b-1)H-1-2c_\infty\}.
\end{equation}
Section~\ref{sec:contact} proves this estimate directly by applying the surface construction in a small disk and derives the resulting bound on all continued-fraction partial-quotient degrees. The estimate is the additive-constant, or $\varepsilon=0$, form of the function-field Roth problem. Uchiyama's theorem \cite[Theorem 2]{Uchiyama61} gives the exponent $2+\varepsilon$ for every $\varepsilon>0$; effective bounds were studied by Ru \cite{Ru00}. In his 2016 preprint, Zannier \cite[Remark 1.2(ii)]{Zannier19} discusses the stronger function-field Roth question and the known algebraic-degree-at-most-three cases. Aptekarev and Yattselev \cite[Section 5.4]{AY22} formulate the additive-constant estimate as the Gonchar--Chudnovskies conjecture. The explicit estimate above proves that form for the complex algebraic germs considered here.

\section{Algebraic and approximation conventions}\label{sec:algebraic}

\subsection{Original Pad\'e indices}

We use $\deg0=-\infty$. For a germ holomorphic at infinity, a raw diagonal Pad\'e pair consists of polynomials
\begin{equation}\label{eq:raw-pade}
 \deg\widetilde p_n,\deg\widetilde q_n\le n,\qquad
 \widetilde q_n\ne0,\qquad
 \widetilde q_n f-\widetilde p_n=O(z^{-n-1}).
\end{equation}
To see existence, write $f(z)=\sum_{j\ge0}a_jz^{-j}$. Choose the $n+1$ coefficients of $\widetilde q_n$ to annihilate the $n$ coefficients of $z^{-1},\ldots,z^{-n}$ in $\widetilde q_nf$, and take $\widetilde p_n$ to be its polynomial part. This gives a nonzero solution of a homogeneous linear system.

The rational function is unique. Indeed, for two such pairs $(p_1,q_1)$ and $(p_2,q_2)$,
\[
 p_1q_2-p_2q_1=q_1(q_2f-p_2)-q_2(q_1f-p_1)=O(z^{-1}).
\]
The left side is a polynomial and therefore vanishes. Reduce the pair and write
\begin{equation}\label{eq:raw-factor}
 \widetilde p_n=a_np_n,\qquad \widetilde q_n=a_nq_n,
 \qquad \gcd(p_n,q_n)=1,
 \qquad d_n=\deg q_n,
 \qquad h_n=\deg a_n.
\end{equation}
We may normalize $q_n$ to be monic. Dividing \eqref{eq:raw-pade} by $a_nq_n$ shows that $r_n=p_n/q_n$ is finite at infinity and
\begin{equation}\label{eq:contact-raw}
 m_n:=\ord_\infty(f-r_n)\ge n+d_n+h_n+1.
\end{equation}
In particular $\deg p_n\le d_n$. The actual finite poles of $r_n$ are exactly the zeros of $q_n$, with their multiplicities.

For a germ at a finite expansion point, first translate that point to $t=0$ and put $z=1/t$. A pair $P_n(t),Q_n(t)$ satisfying
\[
 Q_n(t)f(t)-P_n(t)=O(t^{2n+1})
\]
becomes the pair $z^nP_n(1/z),z^nQ_n(1/z)$ in \eqref{eq:raw-pade}. This preserves the index $n$, even when one of the polynomials loses degree or gains a common factor.

\begin{lemma}\label{lem:rational}
If $f=A/B$ is rational in reduced form and is holomorphic at the expansion point, then $[n/n]_f=f$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
At infinity, take $n\ge\max(\deg A,\deg B)$. The pair $(A,B)$ satisfies \eqref{eq:raw-pade} with zero remainder. Uniqueness gives the assertion. The change of expansion point above gives the finite-point case.
\end{proof}

Henceforth $f$ is nonrational. Every error $r-f$ with $r\in\C(z)$ is then a nonzero meromorphic function wherever the selected branch is defined.

\subsection{The defining curve}

Set $X=\PP_z\times\PP_y$, and use the homology classes
\begin{equation}\label{eq:rulings}
 A=[\PP_z\times\{y_0\}],\qquad B=[\{z_0\}\times\PP_y].
\end{equation}
They satisfy $A^2=B^2=0$ and $A\cdot B=1$. Bihomogenization of $F$ gives a curve of class
\begin{equation}\label{eq:curve-class}
 [C]=bA+HB.
\end{equation}
Irreducibility and $b\ge2$ exclude a vertical component. The normalization $\nu:\widetilde C\to C$ is connected, and its two projections have degrees $b$ and $H$. The local delta invariant is
\[
 \delta(C,x)=\dim_{\C}(\nu_*\mathcal O_{\widetilde C}/\mathcal O_C)_x,
 \qquad \delta_C=\sum_{x\in C}\delta(C,x).
\]
The quotient is supported at the finitely many singular points.

The arithmetic genus is $(b-1)(H-1)$. For example, the equation of $C$ and the Euler characteristic formula $\chi(\mathcal O_X(u,v))=(u+1)(v+1)$ give
\[
 \chi(\mathcal O_C)=1-(1-H)(1-b).
\]
The normalization exact sequence
\[
 0\longrightarrow\mathcal O_C\longrightarrow\nu_*\mathcal O_{\widetilde C}
 \longrightarrow\mathcal T\longrightarrow0
\]
has a finite-length quotient of length $\delta_C$. Taking Euler characteristics proves \eqref{eq:genus-delta-intro}.

A single-valued meromorphic branch over a region $V$ defines a section of the projection $\widetilde C\to\PP_z$. Where the branch is finite, its image is the graph $y=f(z)$; at a pole use $u=1/y$ and the graph $u=1/f(z)$. The section is smooth in both charts. Write $C_{\mathrm{phys}}$ for this selected local graph and $C_{\mathrm{ret}}$ for the union of the remaining local branches. For reduced local equations $G_1,G_2$ having no common branch, define
\[
 I_x(C_1,C_2)=\dim_{\C}\mathcal O_{X,x}/(G_1,G_2).
\]
Thus $\kappa_x=I_x(C_{\mathrm{phys}},C_{\mathrm{ret}})$; it is zero if the retained germ is empty.

For two reduced plane-curve germs $C_1,C_2$ with no common branch, the local normalization sequences, together with
\[
 0\longrightarrow\mathcal O_{C_1\cup C_2}
 \longrightarrow\mathcal O_{C_1}\oplus\mathcal O_{C_2}
 \longrightarrow\mathcal O_X/(G_1,G_2)\longrightarrow0,
\]
give
\begin{equation}\label{eq:delta-union}
 \delta(C_1\cup C_2)=\delta(C_1)+\delta(C_2)+I(C_1,C_2).
\end{equation}
Applying this with $C_1$ equal to the smooth selected graph yields
\begin{equation}\label{eq:delta-physical}
 \delta(C,x)=\delta(C_{\mathrm{ret}},x)+\kappa_x.
\end{equation}
Consequently $\kappa_D$ is finite and $0\le\kappa_D\le\delta_C$. Formula~\eqref{eq:budget-positive} follows. The poles of the selected branch form a finite divisor, and $P_D\le H$, since the meromorphic function $y$ on $\widetilde C$ has degree $H$.

\subsection{Divisors and boundary orientations}

Let $U\subset\PP_z$ be a compact connected bordered region with smooth boundary. Its interior is used when counting zeros and poles. Boundaries will always avoid the divisors being counted. For a nonzero meromorphic function $v$ near $U$, write
\[
 \deg_U\operatorname{div}(v)=\sum_{z\in\Int U}\ord_zv.
\]
This is the degree of a signed divisor. The boundary orientation is the one induced from the complex orientation of $U$, so
\begin{equation}\label{eq:arg-principle}
 \deg_U\operatorname{div}(v)=\frac{1}{2\pi i}\int_{\partial U}\frac{dv}{v}.
\end{equation}
Since $U$ lies in the sphere, it has genus zero. If it has $k$ boundary components, the closures $\Omega_1,\ldots,\Omega_k$ of its complementary components are closed disks and $\chi(U)=2-k$. We write $\Omega$ for their union and count divisors in their interiors.

\section{Capacity convergence and suitable boundaries}\label{sec:capacity}

We use the following form of Stahl's theorem \cite[Theorems 2.2--2.4]{Stahl96}. For the algebraic germ $f$ there is a domain of convergence in capacity, containing infinity. There is also a canonical domain $D$ characterized by:
\begin{enumerate}[label=(\roman*)]
\item $f$ extends as a single-valued meromorphic function to $D$ and $\infty\in D$;
\item $\capc(\PP\setminus D)$ is minimal among domains with this property;
\item $D$ is the union of all domains attaining this minimum.
\end{enumerate}
The convergence-domain representative and $D$ differ by a set of capacity zero, and $D$ is dense in the sphere.

Capacity on a compact set in a finite coordinate chart means logarithmic capacity. The notion of a polar set and local convergence in capacity are unchanged under a change of such a chart. The energy and transfinite-diameter descriptions of capacity are given in \cite[Chapter 5]{Ransford95}.

\begin{lemma}\label{lem:capacity-projection}
Let $E$ be a compact planar set and $h:E\to\C$ an $L$-Lipschitz map. Then
\begin{equation}\label{eq:lip-cap}
 \capc(h(E))\le L\capc(E).
\end{equation}
If $A\subset\mathbb R$ is compact, its Lebesgue measure satisfies $|A|\le4\capc(A)$.
\end{lemma}
\begin{proof}
For $s\ge2$, the $s$th transfinite diameter is the supremum of
\[
 \left(\prod_{i<j}|z_i-z_j|\right)^{2/(s(s-1))}
\]
over $s$ points of the compact set. Lift any configuration in $h(E)$ to $E$ and apply the Lipschitz inequality to each factor. Passing to the limit proves \eqref{eq:lip-cap}.

For the second assertion put $l=|A|$. When $l>0$, the quantile map of Lebesgue measure on $A$ sends $[0,l]$ into $A$ and expands distances: an interval of length $x_2-x_1$ contains at most that much Lebesgue mass. More explicitly, if $T(t)$ is a generalized inverse of $x\mapsto|A\cap(-\infty,x]|$, then $T(t_2)-T(t_1)\ge t_2-t_1$ for $0<t_1<t_2<l$. The transfinite-diameter formula gives $\capc(A)\ge\capc([0,l])=l/4$. The case $l=0$ is immediate.
\end{proof}

\begin{lemma}\label{lem:capacity-union}
Let $A_1,A_2$ be compact subsets of a disk of radius $R\ge1$. If $\capc(A_i)\le\eta<1$ for $i=1,2$, then
\begin{equation}\label{eq:capacity-union}
 \capc(A_1\cup A_2)\le\sqrt{2R\eta}.
\end{equation}
Capacity is continuous on decreasing sequences of nonempty compact sets. In particular a compact polar set has compact neighborhoods of arbitrarily small capacity.
\end{lemma}
\begin{proof}
Split a probability measure on $A_1\cup A_2$ into masses $s$ and $1-s$, assigning points of the overlap to either piece. The self-energies are at least $\log(1/\eta)$ and the cross-kernel $\log(1/|z-w|)$ is at least $-\log(2R)$. The total energy is at least
\[
 [s^2+(1-s)^2]\log(1/\eta)-2s(1-s)\log(2R)
 \ge\tfrac12\log\bigl(1/(2R\eta)\bigr).
\]
Taking the infimum over measures and exponentiating proves \eqref{eq:capacity-union}. A measure of infinite energy satisfies the same lower bound.

For compact sets $K_j\downarrow K$, each fixed transfinite diameter decreases to that of $K$, by compactness of the maximizing configurations. Capacity is the infimum of these diameters. Interchanging the two infima proves continuity from above. Apply this to closed neighborhoods of a compact polar set in a fixed disk.
\end{proof}

\begin{lemma}\label{lem:canonical-convergence}
The sequence $r_n$ converges in capacity to the selected branch on every compact subset of $D$ on which $f$ is finite. It converges in the chordal metric in capacity on every compact subset of $D$. Limits in capacity of meromorphic functions are unique.
\end{lemma}
\begin{proof}
Write $D_0$ for Stahl's convergence-domain representative. A relatively closed polar set does not disconnect a planar domain. One elementary verification is local: for a point outside a compact polar set, radial projection onto directions is Lipschitz on the set. Lemma~\ref{lem:capacity-projection}, applied in finitely many angular charts, makes the set of forbidden directions have length zero. Given two points in a disk outside the polar set, choose an intermediate point outside the two zero-area sets swept out by the forbidden rays. The two joining segments avoid the polar set. A finite chain of disks proves the domain assertion. It follows that $D\cap D_0$, obtained from $D$ by a relatively closed polar omission, is connected. The two continuations agree near infinity and hence agree there throughout.

Let $K\Subset D$ lie in a finite coordinate chart and avoid poles of $f$. The omitted subset $K\setminus D_0$ is compact and polar. Cover it by the interior of a compact neighborhood $N$ of arbitrarily small capacity. The set $K\setminus\Int N$ is compact in $D\cap D_0$, so its error bad sets have capacities tending to zero. The bad set on $K$ is contained in the union of one of these sets and $N$. Lemma~\ref{lem:capacity-union}, followed first by $n\to\infty$ and then by $\capc(N)\to0$, proves the assertion. A finite cover by coordinate charts handles the sphere. For a compact set meeting poles of $f$, remove small closed disks around those finitely many points. On the complement, $\chi(r_n,f)\le|r_n-f|$ gives convergence in capacity. The disks have arbitrarily small capacity; repeated use of Lemma~\ref{lem:capacity-union} then gives chordal convergence in capacity on the whole compact set.

If two meromorphic capacity limits differed, their chordal distance would be bounded below by a positive constant on a small closed disk avoiding their poles. The triangle inequality makes the two corresponding error bad sets cover that disk. Equation~\eqref{eq:capacity-union} would force its positive capacity to tend to zero. This contradiction proves uniqueness.
\end{proof}

Call a fiber exceptional if its base point is a critical value of $\widetilde C\to\PP_z$, the projection of a singular point of $C$, or the projection of a point of $C$ on $y=\infty$. These form a finite set of base points.

\begin{lemma}[Suitable boundaries]\label{lem:good-boundary}
Let $K\Subset D$. There is a fixed finite collection of collars and, for every sufficiently large original $n$, a compact connected bordered region $U_n\Subset D$ such that:
\begin{enumerate}[label=(\roman*)]
\item $\Int U_n$ contains $K$, infinity, all poles of $f$ in $D$, and all selected-branch intersections contributing to $\kappa_D$;
\item on $\partial U_n$, both $f$ and $r_n$ are finite and $r_n-f\ne0$;
\item in every fiber above $\partial U_n$, the segment from $f$ to $r_n$ avoids all retained points of $C$;
\item the boundaries avoid the exceptional fibers of $C\to\PP_z$.
\end{enumerate}
Moreover $r_n-f\to0$ uniformly on these boundaries. Each boundary has a collar with the same separation properties; the width of this latter collar may depend on $n$.
\end{lemma}
\begin{proof}
Join a finite cover of the compact set and the indicated finite sets by arcs inside $D$, and take a smooth compact neighborhood of this connected set. Perturb its finitely many boundary curves away from the exceptional fibers. Choose pairwise disjoint fixed closed collars compactly contained in $D$, avoiding all the exceptional fibers and all poles of $f$. Compactness gives a positive uniform separation of the selected sheet from the remaining points of each fiber.

Capacity convergence on the finite union of collars gives numbers $\eta_n\downarrow0$ for which the compact bad sets
\[
 Z_n=\{z:|r_n(z)-f(z)|\ge\eta_n\}
\]
in the closed collars have capacities tending to zero. At a pole of $r_n$ the error is interpreted as infinity. For each fixed $\eta>0$, the closed bad set with error at least $\eta$ is contained in the bad set with error greater than $\eta/2$. Apply convergence successively to the thresholds $1,1/2,1/3,\ldots$, assigning a sufficiently late index to each threshold. This gives the stated choice of $\eta_n$.

On each collar, the signed normal coordinate $\rho$ is Lipschitz. Lemma~\ref{lem:capacity-projection} implies that the set of bad levels $\rho(Z_n)$ has length tending to zero. Hence its complement in the fixed interval of levels contains a nonempty open interval for all large $n$. Exclude also the finitely many levels through a zero of $r_n-f$. Choose a remaining level in every collar. The resulting curves bound a region $U_n$ with the same topology as the initial one, containing all the specified sets.

Their errors are nonzero and at most $\eta_n$. For large $n$, uniform separation from the retained fiber points ensures that every segment from $f$ to $r_n$ avoids them. These open conditions persist on a narrower collar of the chosen compact boundary.
\end{proof}

\section{Relative surface constructions}\label{sec:local-surfaces}

The orientation-reversal method follows \cite[proof of Theorem 5.3]{Pejkovic26}; the formulas below specify the boundary attachments and the treatment of singularities needed here.

\subsection{A folded annulus}

Let $\gamma$ be one boundary component of a bordered region $U$. Suppose $f$ and $r$ are finite and distinct near $\gamma$, and the fiber segments joining them avoid the retained branches of $C$. Choose collar coordinates $(\rho,\theta)$ with $U$ on $\rho<0$, $\theta\in\mathbb R/2\pi\mathbb Z$, and complex base orientation $d\rho\wedge d\theta$. Write $z=z(\rho,\theta)$ and $e(z)=r(z)-f(z)$.

Choose $a>0$ small enough to stay in the collar. Let $T:[0,1]\to[0,1]$ be smooth, with $T'(t)>0$ for $0<t<1$, $T(0)=0$, $T(1)=1$, and all positive-order derivatives zero at both endpoints. For example normalize the integral of $\exp(-1/[t(1-t)])$ over $0<t<1$. Put
\begin{equation}\label{eq:annulus-param}
 \rho(t)=-a\sin(\pi t),\qquad
 (t,\theta)\longmapsto
 \bigl(z(\rho(t),\theta),\,f(z(\rho(t),\theta))+T(t)e(z(\rho(t),\theta))\bigr).
\end{equation}

\begin{lemma}\label{lem:annulus}
Formula~\eqref{eq:annulus-param} gives a smooth embedded annulus. It attaches to the positive physical graph on the exterior side of $\gamma$ and to the negatively oriented graph of $r$ on the same exterior side. Its interior lies over $U$ and misses every retained branch of $C$.
\end{lemma}
\begin{proof}
Since $e\ne0$ on the collar, the coordinate change
\begin{equation}\label{eq:annulus-coordinate}
 (z,y)\longmapsto\left(z,\frac{y-f(z)}{e(z)}\right)
\end{equation}
is a single-valued smooth diffeomorphism of the finite fiber chart. Its real Jacobian is block triangular, and its fiber determinant is $|e(z)|^{-2}>0$. In these coordinates the annulus is
\[
 (t,\theta)\longmapsto\bigl(\rho(t),\theta,T(t),0\bigr).
\]
The arc $t\mapsto(\rho(t),T(t))$ is injective because $T$ is strictly increasing. Its derivative never vanishes: away from $t=1/2$ one has $\rho'(t)\ne0$, while $T'(1/2)>0$. This proves both injectivity and immersion of the annulus, including its fold.

Near the first endpoint, $\rho$ is an invertible normal coordinate and $T$ is flat at zero. Extending $T$ by zero gives exactly the complete jet of the physical graph across the boundary. Near the second endpoint, extend $T$ by one; flatness gives the complete jet of the rational graph. Both graph pieces lie on the side $\rho\ge0$, so these extensions are smooth attachments.

Orient the annulus by $d\theta\wedge dt$. The base orientation pulls back to $-\rho'(t)d\theta\wedge dt$. It is positive near $t=0$ and negative near $t=1$. The two end orientations therefore agree with the positive physical graph and the negative rational graph, respectively. The annulus interior lies over $\rho<0$, where both of these graph pieces have been removed. The segment-separation hypothesis excludes the retained curve there.
\end{proof}

\subsection{Smoothing a singularity while keeping a graph fixed}

For a reduced plane-curve germ with $s$ branches and delta invariant $\delta$, its Milnor fiber is connected and has Euler characteristic
\begin{equation}\label{eq:milnor-euler}
 \chi(M)=s-2\delta.
\end{equation}
The Milnor formulas are $\mu=2\delta-s+1$ and $\chi(M)=1-\mu$; see \cite[Theorem 10.5 and its proof]{Milnor68}. Here $\mu$ is the Milnor number, the dimension of the local algebra $\C\{z,w\}/(G_z,G_w)$ for a reduced local equation $G=0$. Replacing the $s$ local disks of the normalization by this fiber lowers Euler characteristic by $2\delta$.

\begin{lemma}\label{lem:relative-milnor}
Let $C_0$ be a reduced plane-curve germ, and let $L$ be a smooth holomorphic graph through the germ's center, sharing no branch with $C_0$. In a sufficiently small ball, one can replace $C_0$ by its Milnor smoothing, with the following properties: it agrees with the old curve near the boundary of the ball; the graph $L$ remains fixed; and it meets $L$ transversely in exactly $I(C_0,L)$ points, all with positive complex intersection sign. The relative replacement adds no topology beyond the Milnor fiber.
\end{lemma}
\begin{proof}
Straighten the graph by holomorphic coordinates so that $L=\{w=0\}$, and write a reduced equation $G(z,w)=0$ for $C_0$. The function $G(z,0)$ has an isolated zero of order $M=I(C_0,L)$. By the argument principle, for sufficiently small generic $\eta\ne0$ the equation $G(z,0)=\eta$ has exactly $M$ simple solutions in a small disk. Taking $\eta$ also to be a regular value of $G$ makes $G=\eta$ smooth. Its intersections with $L$ are transverse intersections of holomorphic curves, hence positive.

To arrange exact boundary agreement, choose $0<R_0<R_1$ below one Milnor radius, so every intermediate sphere is transverse to the old curve, and so the closed shell $R_0\le R\le R_1$ contains none of the original intersections with $L$. Here $R$ is the Euclidean radial coordinate in the chosen local chart. On the old curve in the shell, $dG$ has real rank two and $R$ is noncritical on its kernel. Thus the ambient map
\[
 (R,\Re G,\Im G)
\]
has rank three there. Choose a smooth cutoff $\beta(R)$ equal to one near $R_0$ and zero near $R_1$, and replace the equation in the shell by
\begin{equation}\label{eq:relative-smoothing}
 G(z,w)=\eta\beta(R).
\end{equation}
Outside a fixed neighborhood of the old curve in this compact shell, $|G|$ has a positive minimum. For small $\eta$, the new zero set is therefore contained in that neighborhood, where the rank-three property persists for
\[
 (R,\Re(G-\eta\beta(R)),\Im(G-\eta\beta(R))).
\]
The new shell is smooth, and its radial projection is a proper submersion. On it choose a smooth tangent vector field $V$ with $dR(V)=1$, for example the normalized gradient of $R$ in the induced metric. Its flow identifies successive radial fibers throughout the compact shell. Thus the shell is a product of a link with the radial interval. It agrees with the genuine Milnor fiber at the inner end and with the old curve, including all derivatives, at the outer end. The ordered real equations $\Re(G-\eta\beta)=\Im(G-\eta\beta)=0$, together with the ambient complex orientation, orient the shell. At both ends this orientation agrees with the complex orientation of the adjoining curve.

On the compact part of $L$ in this shell, $|G|$ has a positive minimum. Choose $|\eta|$ smaller than this minimum. Equation~\eqref{eq:relative-smoothing} then has no intersection with $L$ in the shell. All $M$ transverse intersections lie in the inner ball, where the equation is $G=\eta$. The product shell adds neither components nor handles. If $C_0$ is already smooth, the same construction applies with $\delta=0$ and separates any tangency to $L$.
\end{proof}

\subsection{Resolving negative intersections}

\begin{lemma}\label{lem:negative-resolution}
A transverse intersection between a positively oriented complex curve and a negatively oriented complex curve can be replaced, relative to a small ball, by an embedded oriented annulus. Each such replacement decreases Euler characteristic by two and preserves the ambient homology class.
\end{lemma}
\begin{proof}
Choose local holomorphic coordinates so that the two underlying curves are the $x$- and $y$-axes, the first with positive complex orientation and the second with negative complex orientation. Let $(a(t),b(t))$ be an embedded arc in the first quadrant from $(a_0,0)$ to $(0,b_1)$, with $a$ decreasing, $b$ increasing, and with flat departures from the two axes. The map
\begin{equation}\label{eq:negative-annulus}
 (t,\theta)\longmapsto\bigl(a(t)e^{i\theta},b(t)e^{i\theta}\bigr)
\end{equation}
is an embedded annulus. It agrees smoothly with the axes at its ends. With orientation $d\theta\wedge dt$, its $x$-end has complex orientation since $a'<0$, and its $y$-end has the reverse complex orientation since $b'>0$. An interior model is $x\overline y=\eta$ with $\eta>0$.

Deleting two disks and adding an annulus changes Euler characteristic by $-2$. The old and new pieces agree near the boundary of the ball; their difference is a closed two-cycle in a ball and is null-homologous. An annular resolution joins two local branches and thus merges components or preserves the existing component count.
\end{proof}

\section{The complementary surface}\label{sec:surface}

Let $U$ be a compact connected bordered region containing infinity, and suppose the selected branch $f$ extends meromorphically to a neighborhood of $U$. Let $r=P/Q$ be a reduced rational function finite at infinity, and put $d=\deg Q$. Assume that each boundary component satisfies the separation conditions of Lemma~\ref{lem:good-boundary}. The complementary disks are $\Omega_1,\ldots,\Omega_k$.

Let $p$ be the total pole order of $f$ in $U$, and let $q_U,q_\Omega$ be the total pole orders of $r$ in $U,\Omega$. Thus
\begin{equation}\label{eq:degree-split}
 d=q_U+q_\Omega.
\end{equation}
Let $I_U,I_\Omega$ be the intersection multiplicities of $C$ with the full graph $\Gamma_r$ over the two regions, and let $\kappa_U$ be the sum of the selected-branch intersection numbers over $U$. All these counts include local multiplicities; $I_U$ and $\kappa_U$ include the points over base infinity.

\begin{proposition}[Complementary surface]\label{prop:surface}
There is a connected smooth embedded oriented surface $S\subset X$ such that
\begin{equation}\label{eq:surface-class}
 [S]=(b-1)A+(H-p-q_\Omega)B
\end{equation}
and
\begin{equation}\label{eq:surface-genus}
 g(S)\le\pa(C)-\kappa_U+I_\Omega,
 \qquad \pa(C)=(b-1)(H-1).
\end{equation}
\end{proposition}
\begin{proof}
Remove the interior of the selected copy of $U$ from the normalization $\widetilde C$. Map the remaining surface into $X$ by $\nu$. At a singular image point over $U$, this retains the local branches other than the selected graph; over $\Omega$, it retains every branch. Attach the $k$ negatively oriented graph disks of $r$ over $\Omega_j$, using Lemma~\ref{lem:annulus} along their boundaries. Distinct boundary collars have disjoint base projections. Their annuli are disjoint from all retained branches and from the cap interiors.

Before resolving the image singularities and cap intersections, the Euler characteristic of the underlying abstract surface is
\begin{equation}\label{eq:initial-euler}
 (2-2g)-(2-k)+k=2k-2g.
\end{equation}
Every component of $\widetilde C\setminus\Int U$ has a boundary: a component with empty boundary would be both open and closed in the connected surface $\widetilde C$. Hence there are at most $k$ components. Attaching the cap disks and annuli does not increase this number.

Equation~\eqref{eq:delta-physical} gives the sum of the delta invariants of the retained curve germs as
\begin{equation}\label{eq:retained-delta}
 \delta_C-\kappa_U.
\end{equation}
Smooth these germs in pairwise disjoint small balls. At points also on a rational cap, use Lemma~\ref{lem:relative-milnor}; elsewhere use its boundary-relative smoothing without a specified graph. Resolve a smooth tangency to a cap in the same way. The total Euler cost of these smoothings is $2(\delta_C-\kappa_U)$, by \eqref{eq:milnor-euler}. The cap intersections have become precisely $I_\Omega$ transverse complex-positive intersections before reversing the cap orientation, and thus precisely $I_\Omega$ negative intersections with the oriented caps. Apply Lemma~\ref{lem:negative-resolution} at each one.

The resulting surface is embedded and smooth. If it has $c$ components, the connected Milnor fibers and the annular resolutions give $c\le k$. Its Euler characteristic is
\begin{equation}\label{eq:final-euler}
 \chi(S_0)=2k-2g-2(\delta_C-\kappa_U)-2I_\Omega.
\end{equation}
If the component genera are $g_1,\ldots,g_c$, then
\begin{align}
 \sum_{i=1}^c g_i
 &=c-\tfrac12\chi(S_0)\notag\\
 &=g+\delta_C-\kappa_U+I_\Omega+c-k\notag\\
 &=\pa(C)-\kappa_U+I_\Omega+c-k
 \le\pa(C)-\kappa_U+I_\Omega.\label{eq:genus-sum}
\end{align}

We compute the homology class using closed test fibers. A generic vertical fiber above a point of $\Int U$, away from the collars and modification regions, meets exactly the $b-1$ retained sheets, positively. This gives the coefficient of $A$.

For the other coefficient, choose a finite generic target value $Y$ whose modulus is larger than the moduli of all boundary and annulus fiber values, and which avoids the finitely many target values of singularities and original cap intersections. The horizontal fiber $y=Y$ has $H$ positive intersections with $C$. On each boundary component, $f-Y$ is homotopic through nonzero values to the constant $-Y$. The argument principle on $U$ therefore says that the removed selected copy of $U$ contains precisely $p$ intersections with $y=Y$. On each complementary disk the same argument applied to $r-Y$ counts its poles. The negative caps consequently contribute $-q_\Omega$ intersections. The annuli miss this test fiber. Choose the local modification balls after $Y$, small enough to miss it. The relative modifications preserve the intersections algebraically. Thus the coefficient of $B$ is $H-p-q_\Omega$, proving \eqref{eq:surface-class} for $S_0$.

Finally, connect its components by tubes. General position gives arcs whose interiors miss the finitely many surfaces, since an arc and a surface have total dimension three in a four-manifold. Take these arcs mutually disjoint and attach thin oriented tubes. A tube between different components adds their genera, preserves the sum of their homology classes, and reduces the number of components by one. The resulting connected surface $S$ has genus $\sum_i g_i$. Equations~\eqref{eq:surface-class} and \eqref{eq:surface-genus} follow.
\end{proof}

The smooth minimum-genus theorem for $S^2\times S^2$ states that a connected smooth embedded oriented surface representing $aA+cB$, with $a,c\ne0$, has genus at least
\begin{equation}\label{eq:min-genus}
 (|a|-1)(|c|-1).
\end{equation}
This is the $g=0$ case of \cite[Theorem 1]{LiLi97}; see also \cite[Corollary 1.3]{Ruberman96}. The statement includes nonprimitive classes. Reversing the orientation of either factor changes the sign of the corresponding coefficient and preserves the genus of the embedded surface, which accounts for the absolute values.

\begin{corollary}\label{cor:outer-intersection}
Under the hypotheses of Proposition~\ref{prop:surface},
\begin{equation}\label{eq:outer-lower}
 I_\Omega\ge(b-2)(q_\Omega+p-H-1)-\pa(C)+\kappa_U.
\end{equation}
\end{corollary}
\begin{proof}
Put $a=b-1\ge1$ and $c=H-p-q_\Omega$. If $c\le-1$, equation~\eqref{eq:min-genus} gives
\[
 g(S)\ge(b-2)(q_\Omega+p-H-1).
\]
If $c\ge0$, the right side equals $(b-2)(-c-1)\le0$, and the same inequality follows from $g(S)\ge0$. Compare with \eqref{eq:surface-genus} in either case.
\end{proof}

\section{The exact divisor inequality}\label{sec:divisor}

Keep the hypotheses and notation of Section~\ref{sec:surface}, and suppose
\[
 m=\ord_\infty(r-f)>0.
\]
Let $z_U$ be the number of finite zeros of $r-f$ in $U$, counted with multiplicity. Let $P_U(r-f)$ denote its actual total pole order there and put
\begin{equation}\label{eq:epsilon}
 \epsilon=p+q_U-P_U(r-f)\ge0.
\end{equation}
The inequality holds pointwise before summation, since the pole order of a difference is at most the sum of the two pole orders. It includes cancellations at common poles.

\begin{proposition}[Divisor inequality]\label{prop:divisor}
One has
\begin{equation}\label{eq:divisor-final}
 q_U+z_U+m-2d+\epsilon
 \le 2(b-1)H-1+p-2\kappa_U.
\end{equation}
\end{proposition}
\begin{proof}
The graph $\Gamma_r$ has class $A+dB$. It shares no component with the irreducible curve $C$, since $f$ is nonrational. The product intersection formula gives
\begin{equation}\label{eq:total-intersection}
 I_U+I_\Omega=(bA+HB)\cdot(A+dB)=bd+H.
\end{equation}

We first compute the signed divisor degree of $F(z,r(z))$. At a finite base point where $r$ is finite, its order is the local intersection multiplicity. If $r$ has a pole of order $t$, use $u=1/y$ and the regular equation
\[
 \widehat F(z,u)=u^bF(z,1/u).
\]
Since $u=1/r$ has zero order $t$, the order of $F(z,r)$ is the local intersection multiplicity minus $bt$. At base infinity use $w=1/z$ and the regular equation
\[
 F_\infty(w,y)=w^HF(1/w,y).
\]
Both $f$ and $r$ are finite there, and the affine pullback has order equal to the local intersection multiplicity minus $H$. Summing the three local computations gives
\begin{equation}\label{eq:F-divisor}
 \deg_U\operatorname{div}(F(z,r))=I_U-H-bq_U.
\end{equation}

For the derivative along the selected branch, analytic division at a finite-valued point gives $F=(y-f)G$, with $G$ an equation of the retained branches up to a unit. Thus the order of $F_y(z,f)$ there is $\kappa_x$. At a physical pole of order $s$, differentiate the target-chart equation above and restrict to the curve:
\[
 \widehat F_u(z,u)=-u^{b-2}F_y(z,1/u),
 \qquad
 F_y(z,f)=-u^{2-b}\widehat F_u(z,u),\quad u=1/f.
\]
The order is consequently $\kappa_x-(b-2)s$. At base infinity, $(F_\infty)_y=w^HF_y$ gives the contribution $c_\infty-H$. Therefore
\begin{equation}\label{eq:Fy-divisor}
 \deg_U\operatorname{div}(F_y(z,f))=\kappa_U-H-(b-2)p.
\end{equation}
Irreducibility in characteristic zero ensures that this derivative is not identically zero.

On the boundary collar the polynomial quotient
\[
 G(z,y)=\frac{F(z,y)}{y-f(z)}
\]
is holomorphic, and $G(z,f)=F_y(z,f)\ne0$. For $0\le t\le1$, the functions
\begin{equation}\label{eq:boundary-homotopy}
 H_t(z)=\frac{G(z,f(z)+t(r(z)-f(z)))}{G(z,f(z))}
\end{equation}
are nonzero on every boundary component, by segment separation. Since $H_0=1$, the winding of $H_1$ is zero. Also
\[
 H_1=\frac{F(z,r)}{(r-f)F_y(z,f)}.
\]
Apply the argument principle and substitute \eqref{eq:F-divisor}--\eqref{eq:Fy-divisor}. The result is the exact identity
\begin{equation}\label{eq:inner-W}
 I_U=\deg_U\operatorname{div}(r-f)+bq_U-(b-2)p+\kappa_U.
\end{equation}
By \eqref{eq:epsilon},
\[
 \deg_U\operatorname{div}(r-f)=m+z_U-p-q_U+\epsilon,
\]
and hence
\begin{equation}\label{eq:inner-exact}
 I_U=m+z_U+(b-1)q_U-(b-1)p+\kappa_U+\epsilon.
\end{equation}

Subtract this from \eqref{eq:total-intersection} to obtain
\begin{equation}\label{eq:outer-exact}
 I_\Omega=q_U+bq_\Omega+H-m-z_U+(b-1)p-\kappa_U-\epsilon.
\end{equation}
By Corollary~\ref{cor:outer-intersection}, the difference between this expression and
\[
 (b-2)(q_\Omega+p-H-1)-(b-1)(H-1)+\kappa_U
\]
is nonnegative. Collecting the coefficients, that difference is
\[
 q_U+2q_\Omega+2(b-1)H-1+p-m-z_U-2\kappa_U-\epsilon.
\]
Use $q_U+2q_\Omega=2d-q_U$ and rearrange. This gives \eqref{eq:divisor-final}.
\end{proof}

\section{The bound at every original Pad\'e index}\label{sec:indices}

Set
\begin{equation}\label{eq:Cf}
 C_f=B_f+P_D=2(b-1)H-2+P_D-2\kappa_D.
\end{equation}

\begin{proposition}\label{prop:compact-poles}
For every compact $K\Subset D$, there is an integer $N(K)$ such that, for every original $n\ge N(K)$, the actual pole divisor of $r_n$ has degree at most $C_f$ on $K$. The same bound holds for the zeros on $K$ of the reduced denominator homogenized to degree $n$, and for the zeros on $K$ of any raw denominator homogenized to degree $n$.
\end{proposition}
\begin{proof}
Use the region $U_n$ from Lemma~\ref{lem:good-boundary}. All physical poles and selected-branch intersections in $D$ are inside $U_n$, so
\[
 p=P_D,\qquad\kappa_{U_n}=\kappa_D.
\]
Apply Proposition~\ref{prop:divisor} to $r_n$. For the raw factorization \eqref{eq:raw-factor}, define the nonnegative integers
\begin{equation}\label{eq:defects}
 \ell_n=n-d_n-h_n,\qquad
 \tau_n=m_n-n-d_n-h_n-1.
\end{equation}
Then
\[
 m_n-2d_n=\ell_n+2h_n+1+\tau_n,
\]
and the divisor inequality becomes
\begin{equation}\label{eq:ledger}
 q_{U_n}+z_{U_n}+\ell_n+2h_n+\tau_n+\epsilon_n^{\mathrm{pole}}
 \le C_f.
\end{equation}
Here $q_{U_n}$ counts the actual poles, $z_{U_n}$ the finite zeros of $r_n-f$, and $\epsilon_n^{\mathrm{pole}}$ is the nonnegative pole-cancellation term \eqref{eq:epsilon}.

Discarding the other nonnegative terms gives the actual-pole bound. The homogeneous polynomial associated with $q_n$ at degree $n$ has its finite zeros together with $n-d_n=\ell_n+h_n$ copies at infinity. Since infinity belongs to $U_n$, its zero count there is
\[
 q_{U_n}+\ell_n+h_n\le C_f.
\]
For the raw denominator $a_nq_n$, there are at most $h_n$ additional finite zeros in $U_n$ and $n-d_n-h_n=\ell_n$ copies at infinity. Its count has the same upper bound. These estimates hold for every raw pair satisfying \eqref{eq:raw-pade}; the rational function and the suitable boundary are fixed by the original index.
\end{proof}

The constant $C_f$ is independent of $K$; the threshold $N(K)$ may depend on it. In particular, applying the homogeneous bound to a compact neighborhood of infinity gives
\begin{equation}\label{eq:degree-defect}
 n-d_n\le C_f
\end{equation}
for all sufficiently large $n$. Thus $r_n$ is nonconstant for large $n$.

\section{Genuine poles and a common exceptional divisor}\label{sec:exceptional}

\begin{lemma}\label{lem:genuine}
There are effective divisors $G_n\le R_n$ on a full original tail such that $\deg G_n=P_D$ and $G_n\to\Pi_f$ with multiplicities.
\end{lemma}
\begin{proof}
Let $a$ be a pole of $f$ of order $s$. Choose a small disk around $a$ containing no other pole and no zero of $f$, with a circular collar compactly contained in $D$. The boundary-selection argument in Lemma~\ref{lem:good-boundary} gives, for each sufficiently large $n$, a circle in that collar with
\[
 |r_n-f|<|f|.
\]
Both functions are finite and nonzero on the circle. Their boundary values have the same winding number around zero, namely $-s$. The meromorphic argument principle gives
\[
 \#\{\text{zeros of }r_n\}-\#\{\text{poles of }r_n\}=-s
\]
inside that circle. Thus at least $s$ actual pole copies lie in the disk.

This conclusion holds in every sufficiently small fixed neighborhood of $a$ for every sufficiently large original index. Take disjoint fixed neighborhoods of the finitely many poles of $f$. In each one choose the $s$ nearest pole copies to its center, breaking ties arbitrarily. Every selected distance tends to zero by the preceding assertion. Summing the selected copies produces $G_n$, of degree $P_D$, with the stated multiset limit.
\end{proof}

\begin{lemma}\label{lem:common-E}
There is one sequence of effective divisors $E_n$ on a full original tail satisfying \eqref{eq:divisor-main} and \eqref{eq:escape-main}.
\end{lemma}
\begin{proof}
Choose compact sets
\[
 L_1\subset\Int L_2\subset\Int L_3\subset\cdots\Subset D,
 \qquad \bigcup_{j\ge1}\Int L_j=D,
\]
such that $L_1$ contains infinity and fixed neighborhoods of all genuine poles. By increasing the starting index, assume $G_n$ is supported in $L_1$. Proposition~\ref{prop:compact-poles} permits strictly increasing integers $M_j\ge j$ such that
\[
 \deg(R_n|_{L_j})\le C_f\qquad(n\ge M_j).
\]
For $n\ge M_1$, put
\begin{equation}\label{eq:E-definition}
 j(n)=\max\{j:M_j\le n\},\qquad
 E_n=R_n|_{L_{j(n)}}-G_n.
\end{equation}
The maximum is finite since $M_j\ge j$, and $j(n)\to\infty$. The divisor $E_n$ is effective and
\[
 \deg E_n\le C_f-P_D=B_f.
\]
The residual divisor $R_n-G_n-E_n$ is supported outside $L_{j(n)}$, so its poles eventually avoid every compact subset of $D$.

For any $\eta>0$, the set $\{z:d_\sph(z,\Delta)\ge\eta\}$ is compact in $D$, and hence lies in some $L_j$. It eventually contains no residual pole. This proves \eqref{eq:escape-main}.
\end{proof}

\section{Convergence and zero--pole pairing}\label{sec:uniform}

\begin{lemma}\label{lem:fixed-radius}
For every compact $K\Subset D$ and every fixed $\eta>0$,
\begin{equation}\label{eq:fixed-radius}
 \sup_{\substack{z\in K\\d_\sph(z,\supp E_n)\ge\eta}}
 \chi(r_n(z),f(z))\longrightarrow0.
\end{equation}
Distance from the empty support is taken to be $+\infty$.
\end{lemma}
\begin{proof}
Suppose the assertion fails. There are a subsequence, points $z_n\in K$, and $\alpha>0$ such that their distance from $\supp E_n$ is at least $\eta$ but their chordal errors are at least $\alpha$. Extract a subsequence with $z_n\to z_0\in K$. A fixed disk $V\Subset D$ about $z_0$ then contains no exceptional pole for all sufficiently large selected indices.

First suppose $f$ is holomorphic at $z_0$, and choose $V$ away from its poles. The reserved divisors $G_n$ converge to those poles, and the residual poles escape compact subsets. Thus $r_n-f$ is holomorphic on $V$ eventually. Choose a fixed circular collar in $V$ surrounding a smaller disk about $z_0$. Capacity convergence and the level-selection argument give a circle in this collar on which $|r_n-f|\to0$ uniformly. The maximum principle makes the error tend uniformly to zero on the smaller disk, contradicting the choice of $z_n$. The coordinate $w=1/z$ gives the same argument if $z_0=\infty$.

Now suppose $z_0=a$ is a genuine pole of order $s$. Shrink $V$ so that it contains no other pole and no zero of $f$. For large selected indices its only poles of $r_n$ are exactly the $s$ reserved copies converging to $a$. Take a fixed smaller disk $V'\Subset V$ containing these copies. The first part of the proof, applied locally on a compact annulus around $\partial V'$, gives ordinary uniform convergence there. The winding number of $r_n$ on $\partial V'$ is eventually $-s$. Since it has precisely $s$ poles inside, it has no zero inside. Therefore $1/r_n$ and $1/f$ are holomorphic on $V'$, with their zeros at their respective poles. Their boundary difference tends uniformly to zero, and so does their difference in $V'$ by the maximum principle. The identity
\[
 \chi(1/u,1/v)=\chi(u,v)
\]
gives the same contradiction. This proves \eqref{eq:fixed-radius}.
\end{proof}

\begin{proposition}\label{prop:shrinking}
There is one nonincreasing sequence $\varepsilon_n\to0$, independent of the compact set, for which \eqref{eq:uniform-main} holds.
\end{proposition}
\begin{proof}
Fix the divisors $E_n$ from \eqref{eq:E-definition}. Apply Lemma~\ref{lem:fixed-radius} with $K=L_j$ and $\eta=1/j$. Choose strictly increasing integers $T_j\ge j$ such that, for every $n\ge T_j$, the supremum in \eqref{eq:fixed-radius} for this pair is at most $1/j$. Set
\[
 \varepsilon_n=1/j\qquad(T_j\le n<T_{j+1}).
\]
For $n<T_1$ put $\varepsilon_n=1$. Then $\varepsilon_n$ is nonincreasing and tends to zero. For a fixed compact $K\Subset D$, choose $j_0$ with $K\subset L_{j_0}$. Whenever $n$ lies in a block indexed by $j\ge j_0$, the desired supremum is at most the corresponding supremum on $L_j$, and hence is at most $1/j$. This proves the claim for every $K$ using the same radii.
\end{proof}

\begin{proposition}\label{prop:pairing}
For every compact $K\Subset D$, the copies of $E_n$ lying in $K$ admit injective pairings with the actual zero divisor of $r_n$, such that the maximum pairing distance tends to zero.
\end{proposition}
\begin{proof}
If the conclusion failed, some $\eta>0$ and a subsequence would admit no such pairing with maximum distance less than $\eta$. Since $\deg E_n\le B_f$, extract a further subsequence for which the full divisor $E_n$ has constant degree and converges as a multiset on the sphere. Take all its limiting points lying in $K$. The remaining finitely many limiting points have positive distance from the compact set $K$, so every copy currently in $K$ eventually belongs to one of the chosen clusters. Around each chosen point take a small disk of diameter less than $\eta$, with a slightly larger concentric disk compactly contained in $D$. Choose these disks disjoint, exclude all other limit points of the exceptional multiset, and exclude other zeros and poles of $f$. The annuli between the two boundaries eventually contain no exceptional pole. The reserved poles approach the genuine poles and the residual poles escape compacta, so these annuli eventually contain no actual pole either. The regular part of the maximum-principle argument in Lemma~\ref{lem:fixed-radius} gives ordinary uniform convergence on them.

Consider a limiting point $a$ with $e$ exceptional copies. If $f$ is holomorphic there, let $s\ge0$ be its zero order at $a$. The disk eventually contains exactly $e$ poles of $r_n$. The boundary winding number converges to that of $f$, so it is eventually $s$. The argument principle gives exactly $e+s$ zeros of $r_n$ inside. If $a$ is a genuine pole of order $s$, the disk contains exactly $e+s$ poles, including the reserved $s$ copies, and its winding number is $-s$. It therefore contains exactly $e$ zeros. In each case the $e$ exceptional copies can be paired injectively with zeros in that disk. All pairing distances are less than $\eta$.

The argument applies in the coordinate $w=1/z$ at infinity and counts a zero there with its order. Restricting the pairings to those copies currently lying in $K$ gives the desired injection and contradicts the chosen subsequence. Since every fixed positive obstruction is excluded, the best matching distances tend to zero.
\end{proof}

Lemmas~\ref{lem:genuine} and \ref{lem:common-E}, together with Propositions~\ref{prop:shrinking} and \ref{prop:pairing}, prove Theorem~\ref{thm:main}.

\section{The classical spurious-pole formulation}\label{sec:classical}

We use the asymptotic definition of \cite[Definition 2.2]{Stahl96}, with simultaneous multiplicities specified as follows.

\begin{definition}[Simultaneous pole clusters]\label{def:clusters}
Let $\mathcal N\subset\NN$ be infinite. A simultaneous collection consists of finitely many distinct points $a_1,\ldots,a_t$ and effective divisors $T_{i,n}$, $n\in\mathcal N$, such that
\[
 \sum_{i=1}^tT_{i,n}\le R_n,\qquad
 \max_{x\in\supp T_{i,n}}d_\sph(x,a_i)\longrightarrow0
 \quad(n\to\infty,\ n\in\mathcal N).
\]
The maximum over an empty support is zero. Require the subsequence $(r_n)_{n\in\mathcal N}$ to have a meromorphic limit in capacity on a neighborhood of each $a_i$. Let $s_i$ be its pole order at $a_i$, taking $s_i=0$ when the limit is holomorphic there. The spurious multiplicity of this collection at index $n$ is
\[
 \sigma_n=\sum_{i=1}^t\max\{\deg T_{i,n}-s_i,0\}.
\]
Collections are considered on their tails; their degrees may depend on $n$.
\end{definition}

\begin{lemma}\label{lem:local-limit-domain}
If a subsequence of $r_n$ has a meromorphic limit in capacity on an open disk $V$, then $V\subset D$, and the limit equals the selected branch there.
\end{lemma}
\begin{proof}
Let the limit be $g$. On every component of $V\cap D$, Lemma~\ref{lem:canonical-convergence} and uniqueness of capacity limits give $g=f$. Since $D$ is dense, this intersection is nonempty. Thus the two functions glue to a single-valued meromorphic continuation of the original germ on the connected domain $D\cup V$.

Its complement is contained in $\Delta$, so its capacity is at most $\capc(\Delta)$. The defining minimality of $D$ gives the reverse inequality. Hence $D\cup V$ is another minimizing domain. The setwise maximality in Stahl's theorem implies $D\cup V\subset D$. Therefore $V\subset D$, as asserted.
\end{proof}

\begin{proposition}[Equivalent boundedness statements]\label{prop:equivalence}
Fix the reserved divisors $G_n$ of Lemma~\ref{lem:genuine}. For an integer $N\ge0$, the following conditions are equivalent.
\begin{enumerate}[label=(\roman*)]
\item For every compact $K\Subset D$ containing a neighborhood of $\supp\Pi_f$, one has $\deg(R_n|_K)\le P_D+N$ for all sufficiently large $n$.
\item There are effective divisors $E_n\le R_n-G_n$, defined for every sufficiently large original index, with $\deg E_n\le N$, such that $R_n-G_n-E_n$ eventually avoids each compact subset of $D$.
\item Every finite simultaneous collection in Definition~\ref{def:clusters} has $\sigma_n\le N$ for all sufficiently large indices of its defining subsequence.
\end{enumerate}
In (ii), the same $E_n$ contains representatives of all excess pole copies in (iii), on the tail of each collection.
\end{proposition}
\begin{proof}
The implication (i)$\Rightarrow$(ii) is the compact-exhaustion construction in Lemma~\ref{lem:common-E}, with $P_D+N$ in place of $C_f$. Conversely, (ii) implies (i): all $P_D$ copies of $G_n$ eventually lie in such a $K$, the residual divisor eventually avoids $K$, and $E_n$ has degree at most $N$.

Assume (ii) and take a simultaneous collection. Lemma~\ref{lem:local-limit-domain} places its limiting points in $D$ and identifies its local limits with $f$. Choose disjoint closed disks $V_i\Subset D$ about these points, each excluding other poles of $f$. Eventually $T_{i,n}$ is supported in $V_i$, the residual divisor avoids all these disks, and $\deg(G_n|_{V_i})=s_i$. Thus
\[
 \deg T_{i,n}\le s_i+\deg(E_n|_{V_i}),\qquad
 \sigma_n\le\sum_i\deg(E_n|_{V_i})\le N.
\]
For the representative assertion, at each point remove from $T_{i,n}$ the smaller of its multiplicity and that of $G_n$. The remaining divisor is bounded by $E_n$ and has degree at least $\deg T_{i,n}-s_i$. Choose exactly $\max\{\deg T_{i,n}-s_i,0\}$ copies from it. Since the disks are disjoint, these choices together form a sub-divisor of $E_n$. This proves (iii) and the final assertion.

Finally suppose (i) fails. For some such $K$ there are infinitely many indices with $\deg(R_n|_K)\ge P_D+N+1$. On a tail, $G_n$ is supported in $K$. Choose $N+1$ copies from $R_n|_K-G_n$ and pass to a subsequence on which their multiset converges. Group the copies by their distinct limiting points $a_i\in K$. At any $a_i$ that is a pole of $f$, add the corresponding $s_i$ reserved copies of $G_n$. The resulting divisors form a simultaneous collection with total spurious multiplicity exactly $N+1$. Lemma~\ref{lem:canonical-convergence} supplies the local meromorphic capacity limits. This contradicts (iii), proving (i).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:SN}]
For a nonrational germ, Proposition~\ref{prop:compact-poles} and Proposition~\ref{prop:equivalence} apply with $N=B_f$. The same actual pole sub-divisors $E_n$, of degree at most $B_f$, are defined for every index of one full tail and represent the excess copies in every simultaneous collection on its tail. This is bounded spurious multiplicity in the sense of \cite[Definition 2.2]{Stahl96}.

Let $n_0$ start this full tail. For $n<n_0$ put $E_n=R_n$ and set
\[
 N_f=\max\bigl(\{B_f\}\cup\{\deg R_n:n<n_0\}\bigr).
\]
Thus $\deg E_n\le N_f$ at every original index. Lemma~\ref{lem:rational} treats rational germs. The inversion in Section~\ref{sec:algebraic} preserves the original indices and spherical local multiplicities at an arbitrary expansion point.
\end{proof}

\section{Contact orders and continued fractions}\label{sec:contact}

Let $x_\infty$ be the point of the selected branch above infinity, and put
\[
 c_\infty=I_{x_\infty}(C_{\mathrm{phys}},C_{\mathrm{ret}}),
 \qquad
 C_\infty=\max\{c_\infty,\,2(b-1)H-1-2c_\infty\}.
\]

\begin{theorem}\label{thm:contact}
For every reduced rational function $r=P/Q$ finite at infinity,
\begin{equation}\label{eq:contact-final}
 \ord_\infty(f-r)\le2\deg Q+C_\infty.
\end{equation}
\end{theorem}
\begin{proof}
Write $m=\ord_\infty(f-r)$ and $d=\deg Q$. If $m\le c_\infty$, the result follows immediately from $d\ge0$. Suppose $m>c_\infty$ and use $w=1/z$ near infinity. At the selected point, a reduced local equation factors as
\[
 (y-f(w))G(w,y),\qquad G(w,f(w))=w^{c_\infty}v(w),\quad v(0)\ne0.
\]
For $0\le t\le1$, analyticity gives uniformly in $t$
\begin{align*}
 G(w,f(w)+t(r(w)-f(w)))
 &=G(w,f(w))+O(w^m)\\
 &=w^{c_\infty}\bigl(v(w)+O(w^{m-c_\infty})\bigr).
\end{align*}
It is nonzero on a sufficiently small punctured disk. Other local branches centered at different target values stay separated after shrinking the disk. Thus every sufficiently small circle around infinity has the segment-separation property.

Choose the bordered disk $U$ bounded by one such circle, small enough that $f$ and $r$ are finite on $U$ and the only intersection of $C$ with $\Gamma_r$ over $U$ is the selected point over infinity. The local factorization gives
\[
 I_U=m+c_\infty,\qquad \kappa_U=c_\infty,
 \qquad I_\Omega=bd+H-m-c_\infty.
\]
The last equality is the total intersection formula \eqref{eq:total-intersection}. In Proposition~\ref{prop:surface} we now have $k=1$, $p=q_U=0$ and $q_\Omega=d$. The complement of the selected disk in the connected normalization is connected. All subsequent smoothings and resolutions preserve connectedness, so the Euler-characteristic calculation \eqref{eq:final-euler} gives
\[
 [S]=(b-1)A+(H-d)B,\qquad
 g(S)=\pa(C)+bd+H-m-2c_\infty.
\]
The minimum-genus bound, combined with $g(S)\ge0$ when $d\le H$, gives
\[
 g(S)\ge(b-2)(d-H-1).
\]
Substitution of $\pa(C)=(b-1)(H-1)$ yields
\begin{align*}
 m&\le(b-1)(H-1)+bd+H-2c_\infty
       -(b-2)(d-H-1)\\
  &=2d+2(b-1)H-1-2c_\infty.
\end{align*}
This proves \eqref{eq:contact-final}.
\end{proof}

\begin{corollary}\label{cor:continued-fractions}
The polynomial partial quotients of the continued fraction of $f\in\C((z^{-1}))$ have bounded degrees. More precisely, every partial quotient after the polynomial part has degree at most $C_\infty$.
\end{corollary}
\begin{proof}
Write the continued fraction as $f=[a_0;a_1,a_2,\ldots]$, where $a_0$ is constant because $f$ is finite at infinity, and $\deg a_j>0$ for $j\ge1$. The algorithm is infinite because $f$ is nonrational. Let $P_j/Q_j$ be its convergents, with
\[
 P_{-2}=0,\quad P_{-1}=1,\qquad
 Q_{-2}=1,\quad Q_{-1}=0,
\]
and $P_j=a_jP_{j-1}+P_{j-2}$, $Q_j=a_jQ_{j-1}+Q_{j-2}$. Substitution in the determinant reverses its sign at each step, giving
\[
 P_jQ_{j-1}-P_{j-1}Q_j=(-1)^{j+1}.
\]
Thus the convergents are reduced. Since $Q_0=1$ and $\deg a_j>0$, induction in the recurrence gives $\deg Q_j=\deg a_j+\deg Q_{j-1}>\deg Q_{j-1}$ for $j\ge1$. The numerator recurrence gives $\deg P_j\le\deg Q_j$. For the complete quotient $f_{j+1}=[a_{j+1};a_{j+2},\ldots]$,
\[
 f=\frac{P_jf_{j+1}+P_{j-1}}{Q_jf_{j+1}+Q_{j-1}},\qquad
 f-\frac{P_j}{Q_j}
 =\frac{P_{j-1}Q_j-P_jQ_{j-1}}{Q_j(Q_jf_{j+1}+Q_{j-1})}.
\]
Since $f_{j+1}$ has polynomial part of degree $\deg a_{j+1}>0$ and $\deg Q_{j-1}<\deg Q_j$ for $j\ge1$, the denominator has order of growth $2\deg Q_j+\deg a_{j+1}$ at infinity. The same formula holds for $j=0$, since $Q_{-1}=0$ and $Q_0=1$. Hence
\[
 \ord_\infty\left(f-\frac{P_j}{Q_j}\right)
 =2\deg Q_j+\deg a_{j+1}.
\]
Every convergent is finite at infinity. Theorem~\ref{thm:contact} now gives $\deg a_{j+1}\le C_\infty$.
\end{proof}

\EndProofPart
\end{document}